\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,mathrsfs}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-> rsfs10}{}
\usepackage{graphicx,booktabs,tabularx,longtable,array}
\usepackage{microtype,xcolor}
\usepackage{placeins,tocloft}
\usepackage[margin=24mm]{geometry}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hypertexnames=false]{hyperref}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Dtr}{D_{\mathrm{tr}}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\eps}{\varepsilon}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\graphicspath{{./}{figures/}}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,pdftitle={Coherent records of motional phase with certified predictive gain in trapped ions},pdfauthor={Rongzhen Dai}}

\begin{document}
\title{Coherent records of motional phase with certified predictive gain in trapped ions}
\author{Rongzhen Dai\\
\small Independent Researcher, Yangzhou, China\\
\small\href{mailto:dairongzhen3@gmail.com}{dairongzhen3@gmail.com}}
\date{}
\maketitle
\begin{abstract}
We analyze a trapped-ion protocol that records motional phase while retaining the motion for a later interaction. The two inputs have the same phonon-number populations and opposite signs of the coherence between two phonon-number states. The source ion records the sign in its internal states, undergoes a motional restoration step and transfers the phase signature to a probe ion by Coulomb exchange. Final joint fluorescence reads both outputs on every trial without an intermediate photon-scattering measurement. In an axial open-system model with 121 pulse segments, 12 ground and 36 excited internal states, the probability of jointly restoring the source motion and finding the probe in vacuum at the start of exchange is bounded below by 0.97220 and 0.96983 for the two preparations. The probe bright-probability contrast is at least 0.2817. For an equal mixture of the inputs, using the internal record lowers the two-component quadratic prediction loss (Brier loss) by at least 0.02516 relative to the best constant prediction. The positive gain bound follows from accounting for optical-coherence decay over the first 100 ns after eligible pulse switches. With exact shifts on the logical states and one common midpoint shift per segment on the remaining ground states, the gain is still at least 0.02508. We give sufficient tolerances for heating, phase diffusion and residual light shifts.
\end{abstract}


\section{Introduction}
\label{sec:intro}

A motional state can carry information needed in two places: an internal memory that records its phase and another oscillator that responds to the same motion. We consider this situation for two trapped ions in separate wells. The source encodes the sign of its phonon-number coherence in internal hyperfine states, restores the motion and then couples to the probe through Coulomb exchange. Joint fluorescence at the end reveals both the stored label and the probe response. The recovery probability refers to a single joint event at the start of the exchange: the source is in its input motional state and the probe is in its motional ground state. The probe contrast is the difference in bright-outcome probability between the two preparations. The sequence avoids photon recoil from an intermediate measurement and uses both memory outcomes. Its central physical question is how much of the source motion and of the later phase-sensitive response can survive the full driven, dissipative evolution.

Trapped ions provide established operations for transferring information
between motion and internal states. Nonclassical superposition preparation
\cite{BenKish2003} and robust bosonic-state control \cite{Matsos2024}
show how motional information can be manipulated. Phonon-to-spin mappings
have been optimized on multiple input states \cite{Mueller2015}.
In particular, M\"uller \emph{et al.} proposed a selected-branch filtering
sequence that shelves the nonselected population, reverses the mapping on the retained branch, applies a subsequent process, and performs a second mapping and shelving step before final fluorescence. With fluorescence deferred to the end, its probability equals the
initial population of the selected level times the transition
probability under the intervening process. Shelving transfers population into dark internal levels. Coherent mode coupling and nondestructive
discrimination of the motional number states $\ket{0}$ and $\ket{1}$ have
been demonstrated in a three-ion crystal \cite{Hou2024}, and general
oscillator-observable estimation through ancillary-qubit control has
been developed \cite{Krisnanda2026}. Dispersive Ramsey measurements
also encode phonon-number-dependent phases into an internal spin,
allowing number-distribution estimation and conditional parity
filtering \cite{Choi2026}. Joint phonon parity has also been mapped
coherently to spin phase by a spin-dependent beam splitter, enabling
displaced-parity tomography and conditional error mitigation
\cite{Jeon2025}.

For the two preparations studied here, phonon number and undisplaced parity depend only on the common populations. Phase-sensitive measurements, including displaced-parity tomography, can distinguish these orthogonal states. Our task instead couples recording to a subsequent interaction: the two memory outcomes are retained while the source motion is restored and used to drive the probe. The axial open-system calculation follows optical transitions, spontaneous emission, recoil, motion and photon counting from the initial preparation to joint fluorescence.

An earlier study compared a policy that reads an internal record once with predictors restricted to a common output law under the same dynamics \cite{Dai2026Records}. That work bounded worst-preparation risks in total variation or trace distance for chemical and engineered bound-pair models. Here the internal record is read only after the exchange, and the joint fluorescence counts determine the predictive gain for the trapped-ion sequence.

We quantify prediction with a quadratic probability score
\cite{Brier1950,GneitingRaftery2007}. For each trial the memory value specifies a probability for detecting the probe in its bright state. The loss adds the squared errors for the assigned bright and dark probabilities. Its average is smallest when the assigned probability equals the true conditional probability. For the equal input mixture, the best constant prediction is the overall probability that the probe is bright across all trials. A bound on the total variation distance between the ideal readout law of the normalized reference state and the joint readout law in the driven, dissipative model controls how much of the reference prediction gain can be lost. Joint fluorescence counts therefore test how well the record predicts the probe, including incorrect memory assignments and inaccurate probabilities. The score uses every trial without postselection and complements two direct physical measures: source restoration and probe contrast. Section~\ref{sec:comparison} gives the corresponding baseline for phase-insensitive measurements on independent replicas.

The physical challenge is to connect the ideal phase mechanism to the
axial open-system dynamics. The comparison combines finite-basis
propagation error with off-resonant optical coupling, emission,
pulse switching, transfer between source and probe controls, and photon counting. Effective-operator and time-dependent Schrieffer--Wolff--Lindblad
methods relate reduced and driven open-system dynamics, including
drive-induced transients \cite{ReiterSorensen2012,Malekakhlagh2022}.
Finite-time input-output approximation theory bounds joint system--field
evolution \cite{TechakesariNurdin2016}, while a posteriori Lindblad
estimates bound propagation residuals \cite{Etienney2026}.
Recent work treats reduced Lindblad dynamics and contractivity under
time-dependent driving \cite{Grigoletto2026,Wolff2026}.
Decay-sensitive Duhamel estimates and their contractive refinements
appear in rotating-wave and secular approximation theory
\cite{Burgarth2026}. Weighted-domain perturbation theory gives rigorous
finite-energy bounds for bosonic evolutions \cite{Gondolf2024}. Strong-dissipation bounds also apply to initially projected states
\cite{Mobus2025}. Time-convolutionless elimination treats initial fast
components and their decay, and examines state errors in an
infinite-dimensional Rabi model \cite{TokiedaRiva2025}.

A change of Raman drive leaves a transient coherence between the ground and optical excited manifolds. A direct estimate at each switch treats the full discrepancy as an error that can persist until readout. For our sequence this gives distribution-error bounds of 6.753\% and 6.988\% for inputs 0 and 1, respectively, and fails to establish positive predictive gain. Following the coherence through the first 100 ns of the next driven interval reduces the corresponding bounds to 3.441\% and 3.675\%, respectively. Radiative decay damps the initial mismatch, while finite-energy estimates control the simultaneous drive and motion. This establishes positive gain for the same controls. The short-window estimate applies to other switches when a bounded change of basis separates the decaying ground--excited coherence and the continuing drive and motion satisfy the finite-energy action bounds in Eq.~\eqref{eq:switch-action}. A pulse designer can use those bounds along the reference trajectory to check whether the remaining readout error still allows positive gain. Section~\ref{sec:discussion} relates the remaining error allowance to hardware parameters and shows that a simpler diagonal compensation preserves the main result.

\section{Coherent recording and prediction}
\label{sec:task}

\subsection{Inputs and the timing of the record}

Let $S$ denote a source oscillator and $P$ a probe oscillator. An external
preparation procedure selects $s\in\{0,1\}$ with probability $1/2$ and
supplies
\begin{equation}
 \ket{\psi_s}=\frac{\ket{0}+(-1)^s i\ket{3}}{\sqrt{2}}
 \quad\text{on }S.
 \label{eq:inputs}
\end{equation}
The probe begins in its motional vacuum and the internal logical inputs
are fixed. We use $s$ to label the two preparation experiments. The predictor receives the internal record $M$.
If $\phi_n(x)$ are real harmonic-oscillator wave functions, then
\begin{equation}
 \begin{aligned}
 \abs{\psi_s(x)}^2&=\tfrac12\bigl[\phi_0(x)^2+\phi_3(x)^2\bigr],\\
 \Pr_s(N=n)&=\tfrac12(\delta_{n0}+\delta_{n3}).
 \end{aligned}
 \label{eq:equaldiagnostics}
\end{equation}
The three-phonon gap also makes all first and second quadrature
moments coincide because the matrix elements of operators of degree at most
two between $\ket0$ and $\ket3$ vanish. It therefore places the phase-sensitive
difference beyond these low-order diagnostics.

Figure~\ref{fig:protocol} shows the logical levels and pulse sequence. The encoder $\mathsf{E}$ maps the source phase onto an internal control label $\mathsf Q$. A radio-frequency (RF) operation copies this label into the memory $M$. The restoration pulse $\mathsf A$ acts on the source in both memory sectors. The traps are then brought into resonance for Coulomb exchange, and the decoder $\mathsf D$ maps the probe response to an internal label $Y$. Final fluorescence yields the pair $(M,Y)$.

The control objectives specify what restoration means for each input. Let $\chi_0=g$ and $\chi_1=e$, and initialize the memory in $\ket0_M$.
In the matched control frames, the encoder target and the
memory-preserving logical extension of the restoration target are
\begin{align}
 \mathsf{E}_{\rm id}\ket{\psi_s}_S\ket{g,0}_{\mathsf Q M}
 &=e^{i\alpha_s}\ket0_S\ket{\chi_s,0}_{\mathsf Q M},\label{eq:encoder-target}\\
 \mathsf{A}_{\rm id}\ket0_S\ket{\chi_s,m}_{\mathsf Q M}
 &=e^{i\beta_{s,m}}\ket{\psi_s}_S\ket{g,m}_{\mathsf Q M}.
 \label{eq:restore-target}
\end{align}
The design allows each target its own global phase, $\alpha_s$ or $\beta_{s,m}$.

The reference record transfer is
\begin{equation}
 \begin{gathered}
 U_{\rm cp}=\Pi_g^{\mathsf Q}\otimes I_M-i\Pi_e^{\mathsf Q}\otimes X_M,\\
 \ket{g,0}\mapsto\ket{g,0},\qquad
 \ket{e,0}\mapsto-i\ket{e,1}.
 \end{gathered}
 \label{eq:copy}
\end{equation}
Here $\Pi_g^{\mathsf Q}$ and $\Pi_e^{\mathsf Q}$ project onto the two logical control labels,
both embedded in the atomic ground manifold. The operation retains the
control label $\mathsf Q$ and its correlations with both oscillators. The ideal
composition on an input is consequently
\begin{equation}
 \begin{aligned}
 &\mathsf{A}_{\rm id}U_{\rm cp}\mathsf{E}_{\rm id}\ket{\psi_s}_S\ket{g,0}_{\mathsf Q M}\\
 &\quad=(-i)^s e^{i(\alpha_s+\beta_{s,s})}
   \ket{\psi_s}_S\ket{g,s}_{\mathsf Q M}.
 \end{aligned}
 \label{eq:ideal-record-composition}
\end{equation}
The ideal sequence in Eq.~\eqref{eq:ideal-record-composition} restores each source state and leaves its label on the source ion. For $s=1$ the return transition is $e_1=(2,2)$ to $g_1=(3,2)$ in the adiabatic $(F,m_F)$ labels of the ground manifold. To describe a finite pulse, we propagate both memory sectors, with their respective Raman frequencies and the coupling of each sector to the other tone. We also bound the error of the RF copy. The first state comparison takes place after the optical pulses, waits and downward ramp, at the start of resonant exchange. We refer to this point as the pre-exchange time.

\begin{figure}[!htbp]
 \centering\includegraphics[width=\linewidth]{fig01_protocol.pdf}
 \caption{Internal levels and the deferred-readout protocol.
 (a) The four logical states are hyperfine branches of the
 $3^2S_{1/2}$ ground manifold of $^{25}\mathrm{Mg}^{+}$, labeled by
 their adiabatic $(F,m_F)$ values at the field used here. Raman
 controls couple the logical pairs through the optical manifolds. The RF operation transfers the $e$ branch between memory sectors.
 The full model retains all 12 ground and 36 optical excited states.
 The schematic arrows identify
 the logical connections. Level spacings are schematic. (b) The source phase is recorded
 before the Coulomb probe stage. The record remains a quantum degree
 of freedom until the final joint readout. The connectors around the exchange
 block include the waits and trap ramps. The pre-exchange time is at
 the start of resonant exchange, after the downward ramp.
 Both input states undergo the same controls.}
 \label{fig:protocol}
\end{figure}

The joint measurement relates the stored internal label to the phase-sensitive response after exchange.

\subsection{Joint fluorescence and the prediction score}

Write $P_s(m,y)$ for the final source-conditional joint distribution and
$P=(P_0+P_1)/2$ for the equal-prior mixture. The probe contrast
measures how strongly the response depends on the input phase. To test
whether the earlier record predicts that response, a fixed prediction rule assigns
$q_m\in[0,1]$ to the event $Y=1$. We use the two-component Brier loss
\begin{equation}
 \ell(q_m,y)=2(q_m-y)^2.
 \label{eq:brier}
\end{equation}
The factor two is the squared Euclidean loss of the binary probability
vector $(q_m,1-q_m)$ against the observed vector $(y,1-y)$.
For $p=P(Y=1)$, the minimum risk among constant predictors is
$\mathcal R_{\rm c}(P)=2p(1-p)$. The gain of the chosen record-based predictor is
\begin{equation}
 G(P;q)=2p(1-p)-\sum_{m,y}P(m,y)\,2(q_m-y)^2.
 \label{eq:gain}
\end{equation}
We optimize the constant baseline for the distribution being evaluated, so its value changes with the marginal $p$. The predictor $q$
is fixed before making that comparison. All four outcomes enter the
risk, including erroneous record assignments. Each trial therefore contributes to the comparison.

We also report the source-dependent probe probability gap
\begin{equation}
 \Delta(P_0,P_1)=\abs{P_0(Y=1)-P_1(Y=1)}.
 \label{eq:gap}
\end{equation}
This gap identifies a phase-sensitive future response. The gain in
Eq.~\eqref{eq:gain} additionally requires a useful association between
the available record and that response. For a perfectly faithful
preparation record, equal prior probabilities and calibrated predictions
$q_s=P_s(Y=1)$, the gain is $\Delta^2/2$. With an imperfect record,
the loss also penalizes wrong record assignments and inaccurate
probability estimates. This gives a shot-by-shot probabilistic measure of the information retained in $M$. The linear and quadratic total-variation correction in Proposition~\ref{prop:robustness} converts trace-distance bounds for the physical dynamics into a quantitative prediction guarantee.

\subsection{Phase-selective probe response}
\label{sec:mechanism}

The probe performs a phase-selective motional test. In the input
frame of $\mathsf{D}$, the ideal bright effect selects
$\ket{\psi_1}=(\ket{0}-i\ket{3})/\sqrt2$ from the span of levels 0--3.
The other target directions $\ket{\psi_0},\ket{1},\ket{2}$ are assigned
the dark label. This defines the decoder's design target. The implemented
event $Y=1$ is determined by the probe control $\mathsf{D}$ and final
fluorescence measurement, whose complete joint output is used below.

Resonant Coulomb-mediated exchange between ions in separate trapping
wells has been demonstrated experimentally \cite{Brown2011,Harlander2011}.
The source phase reaches this probe test through an exchange of
motional excitation. Near matched trap frequencies, the resonant
quadratic cross term of the Coulomb interaction motivates the model
\begin{equation}
 H_{\rm ex}/\hbar=g a_S^\dagger a_P+\overline g a_P^\dagger a_S,
 \qquad \theta=|g|t,
 \label{eq:exchange-model}
\end{equation}
where $a_S,a_P$ lower the source and probe excitations and $g$ is an
angular-frequency coupling whose phase fixes the transfer phase. For an
ideally reconstructed source and a vacuum probe, an exchange through
$0\le\theta\le\pi/2$ gives
\begin{equation}
 \begin{gathered}
 P_P(0)=\frac{1+\cos^6\theta}{2},\qquad
 P_P(3)=\frac{\sin^6\theta}{2},\\
 \abs{(\rho_P)_{03}}=\frac{\sin^3\theta}{2}.
 \end{gathered}
 \label{eq:idealcoherence}
\end{equation}
The two inputs change the sign of the transferred coherence while
leaving the probe populations equal. The three-quantum transfer phase and the waiting phase
align the input-0 coherence with the $\psi_1$ decoder frame.
Thus input 0 has the larger bright probability despite the index on
the selected decoder state. With the positive
contrast associated with input 0, the ideal probabilities are
\begin{equation}
 p_\pm^*(\theta)=
 \frac{1+\cos^6\theta+\sin^6\theta}{4}
 \pm\frac{\sin^3\theta}{2}.
 \label{eq:idealresponse}
\end{equation}
At the exchange angle $\theta=\pi/4$, these become
$5/16\pm\sqrt2/8$. A perfect early preparation record would then yield
Brier gain $1/16$. The prediction rule in
Section~\ref{sec:prediction} uses the stored approximations to these ideal probabilities. The comparison below includes the full axial Hamiltonian, the finite-duration decoder and the errors introduced by final photon counting.
The ideal exchange model explains the sign and scale of the probe contrast.

\section{The axial control model}
\label{sec:model}

AI-assisted derivation and Python development supported the model analysis. The calculation is documented by the accompanying proofs and the archived verification scripts. Those scripts check motional restoration, the terminal joint probabilities and the resulting prediction bound.

\subsection{Control and atomic-motion model}

The two axial coordinates describe the source and probe motion. For the illuminated $^{25}\mathrm{Mg}^{+}$ ion we retain 12 ground and 36 optically excited internal states. At $B=0.01095\,\mathrm T$ the source logical states $(g_0,e_0,g_1,e_1)$ are the ground-state branches connected adiabatically to the zero-field hyperfine labels $(F,m_F)=(3,1),(2,1),(3,2),(2,2)$, respectively. The probe uses $g_0,e_0$. Both $e_j$ labels therefore belong to the ground manifold. The low axial frequency is $1.1\,\mathrm{MHz}$, the high-to-low frequency ratio is 1.1, and the nominal equilibrium separation $d_{\mathrm{eq}}$ is $70.18\,\mu\mathrm{m}$ (Table~\ref{tab:physical-scales}). This separation is favorable for spatial addressing of a single ion; the model assumes local illumination with the beam waist and alignment chosen accordingly. A Gaussian smoothing width of $1\,\mathrm{nm}$ regularizes the Coulomb potential at coincidence in the full oscillator space. The supplementary material gives the ion mass parameter, static potential terms and atomic coefficients.

Spontaneous scattering in Raman-driven trapped-ion gates includes
internal-state-changing processes and motional recoil \cite{Ozeri2007}.
Let $K(t)=H(t)/h$ be the Hamiltonian in hertz, with $h$
Planck's constant. During an optical segment,
the physical state obeys
\begin{equation}
 \begin{aligned}
 \dot\rho={}&-2\pi i[K(t),\rho]+\sum_\nu L_\nu\rho L_\nu^\dagger\\
 &-\tfrac12\sum_\nu\{L_\nu^\dagger L_\nu,\rho\},\\
 &\sum_\nu L_\nu^\dagger L_\nu=\Gamma\Pi_{\rm exc},
 \end{aligned}
 \label{eq:gksl}
\end{equation}
where $\Pi_{\rm exc}$ projects onto the 36-dimensional optical excited
manifold. All excited states use the common nominal decay rate
$\Gamma=2\pi\times41.3\,\mathrm{MHz}$, the $P_{1/2}$ linewidth
scale \cite{Ozeri2007}. Both fine-structure manifolds use this nominal rate in the specified generator.
Each resolved downward channel includes a unitary motional recoil. We trace over the emitted radiation or retain the resolved channel as a classical record. The same generator describes propagation during the pulses and the evolution immediately after each switch.
The ground block includes independent diagonal frequency shifts
$C_g=\nu_{\rm amp}C_2+\nu_{\rm amp}^2C_4$ for all 12 ground levels (see the supplementary material),
where $\nu_{\rm amp}$ is the segment amplitude scale in hertz, with nominal Raman Rabi frequency $\Omega_R/(2\pi)=2\nu_{\rm amp}$,
while the excited block retains its original Hamiltonian. Here $C_2$ compensates
the diagonal part of the model's second-order same-beam AC Stark shifts and $C_4$ is the
fourth-order correction between Raman branches during $\mathsf{A}$. We set $C_4=0$ for $\mathsf{E},\mathsf{D}$. The largest diagonal shift is about
$234\,\mathrm{kHz}$ and the spread within the ground manifold is below
$1.18\,\mathrm{kHz}$. With the fixed linear polarizations, the leading
same-beam contribution is nearly common across the ground manifold.
The full hyperfine, Zeeman and fourth-order terms enter the quoted
differential spread. The common shift changes the ground-to-excited detuning by at most about $1.7\times10^{-7}$ of the nominal $1.375\,\mathrm{THz}$ detuning. An optical frequency adjustment with consistent phase conventions can absorb a common shift. The smaller relative shifts require control of the detunings of individual transitions. In the reference calculation the individual shifts define a convenient diagonal model. The simpler alternative established in Sec.~\ref{sec:compensation-allowance} retains exact logical shifts and one common midpoint per segment for the remaining ground levels (ten during encoding and decoding, eight during restoration). It changes the final error bound by less than $7.09\times10^{-5}$ and retains a gain of at least 0.02508, with all other model terms unchanged.

The $\mathsf{E},\mathsf{D}$ controls use one pump and one Stokes tone, while $\mathsf{A}$ uses
one pump and two Stokes tones to address both memory sectors.
With the durations and the carrier or red-sideband assignment fixed, we optimized the complex amplitudes by L-BFGS-B, a limited-memory quasi-Newton optimization method with bound constraints. The objective combines a state-mapping or binary-measurement error with an integrated-amplitude penalty. We use the resulting pulse sequence throughout the analysis.

The encoder, restoration pulse and decoder contain 42, 37 and 42 segments, respectively (121 in total). Each of the three optical stages lasts $(3/34375)\,\mathrm{s}$, or approximately $87.27\,\mu\mathrm{s}$. Motion continues during the $10\,\mu\mathrm{s}$ RF copy. Including the waits, the two trap ramps, resonant exchange and a probe phase adjustment gives $630.4\,\mu\mathrm{s}$ before readout. Sequential readout then takes up to $420\,\mu\mathrm{s}$.

The source is the active low-frequency oscillator during $\mathsf{E}$ and $\mathsf{A}$, and the probe during $\mathsf{D}$. We design the trap ramps by solving the Ermakov equation using invariant-based inverse engineering \cite{Chen2010} and include the resulting phases and frame transformations. The ramps control motional excitation during rapid frequency changes. For probe control we reorder the numerical coordinates while retaining the physical identity of each oscillator. Both memory sectors evolve during $\mathsf{A}$, with distinct internal transitions and common motional dynamics.

\begin{table}[!htbp]
\centering\small
\begin{tabular}{p{0.30\linewidth}p{0.64\linewidth}}
\toprule
Quantity & Value or scale \\
\midrule
Source logical states $(g_0,e_0,g_1,e_1)$ &
$(3,1),(2,1),(3,2),(2,2)$ at $B=0.01095\,\mathrm T$ \\
Probe pair & $g_0,e_0$ \\
Axial frequencies and separation $d_{\mathrm{eq}}$ &
$1.10/1.21\,\mathrm{MHz}$; $70.18\,\mu\mathrm m$ \\
Raman displacement &
$\eta_0=\sqrt{8/55}\simeq0.381$ at $1.10\,\mathrm{MHz}$ \\
Single-photon detunings &
Approximately $+1.375\,\mathrm{THz}$ from $P_{1/2}$ and
$-1.375\,\mathrm{THz}$ from $P_{3/2}$ \\
Peak single-photon Rabi frequency &
$\Omega_{\rm 1ph}/(2\pi)\simeq1.13\,\mathrm{GHz}$ \\
Raman coupling scale &
Peak $\nu_{\rm amp}\simeq165\,\mathrm{kHz}$; $\Omega_R/(2\pi)=2\nu_{\rm amp}$, with peak $\simeq330\,\mathrm{kHz}$ \\
Optical sequence &
$42/37/42$ segments (encoding/restoration/decoding), $87.27\,\mu\mathrm s$ per stage \\
Diagonal compensation &
Largest shift $\simeq234\,\mathrm{kHz}$;
within-ground spread $\le1.18\,\mathrm{kHz}$ \\
\bottomrule
\end{tabular}
\caption{Physical scales of the axial control model. Internal
labels $(g_j,e_j)$ are adiabatic $(F,m_F)$ ground-state branches.
The optical excited manifold is shown separately in Fig.~\ref{fig:protocol}(a). With $K=H/h$, a two-level
off-diagonal entry $v$ corresponds to $\Omega/(2\pi)=2|v|$.
The Raman scale is given before multiplication by the motional displacement matrix elements. Both single-photon wavevectors enter the calculation. The quoted detunings include
hyperfine and Zeeman corrections of a few GHz. Full coefficients and
exact pulse durations are given in the supplementary material and the Zenodo archive.}
\label{tab:physical-scales}
\end{table}

\subsection{Final fluorescence readout}

The source readout distinguishes two groups of logical internal levels. The measurement operator for $M=1$ has rank two on the logical source
space. Its readout uses shelving (transfer to dark internal levels) and two sequential bright-state tests,
including the state change conditional on the first test being dark.
The probe has its own RF transfer and threshold count. Each terminal RF
drive addresses the selected ion alone in the model. One implementation to test
applies a magnetic-field gradient during terminal readout to separate the ions'
transition frequencies, then uses frequency-selective RF pulses. The apparatus
error budget must include the effects of the gradient and its switching,
as well as imperfect addressed transfers and excitation of the other ion.
We use the
source counting windows of $80$ and $160\,\mu\mathrm{s}$,
with thresholds 4 and 7, respectively. The probe window is $120\,\mu\mathrm{s}$
with threshold 5. The internal RF operations and count rates are part
of the counting model, detailed in the supplementary material.

With motion-independent resolved transition rates and internal transfers, recoil changes the motion but does not change the bright/dark count probabilities. Mathematically, the adjoint counting maps preserve the space of diagonal internal measurement operators tensored with the identity on motion. For a resolved counting jump
$\widetilde L_{ij}=\sqrt{R_{ij}}\ket{i}\bra{j}\otimes U_{ij}$ with
$U_{ij}^\dagger U_{ij}=I$, we have
\begin{equation}
 \widetilde L_{ij}^\dagger
 \left(\sum_k d_k\ket{k}\bra{k}\otimes I\right)
 \widetilde L_{ij}
 =R_{ij}d_i\ket{j}\bra{j}\otimes I.
 \label{eq:recoil}
\end{equation}
Under the diagonal-Hamiltonian, motion-independence and RF
conditions, this property survives the sequential dark-then-bright
decision. It controls the final label statistics even though recoil
can change the postmeasurement motion. The optical comparison first
relates the full driven state to the logical reference on which the readout bound is evaluated.

\section{Error bounds for the axial dynamics}
\label{sec:bound}

For density operators let
$\Dtr(\rho,\sigma)=\norm{\rho-\sigma}_1/2$, and for classical laws let
$\TV(P,Q)=\tfrac12\sum_x\abs{P(x)-Q(x)}$.
The two comparisons use the same control trajectory. At the start of resonant exchange the reference is the normalized joint state of the motion, source and memory. At readout, it is the normalized decoder endpoint measured with the ideal joint-label effects.

\begin{theorem}[Error bounds before exchange and at readout]
\label{thm:implementation}
Consider the two inputs in Eq.~\eqref{eq:inputs} under the model and control sequence of Section~\ref{sec:model}, with the initial phase of each optical stage and the fixed RF phase. During the first readout RF interval the probe Hamiltonian is block diagonal in its ground and excited manifolds and its optical jumps are downward. Combining the component inequalities derived in the supplementary material with their numerical bounds for these controls and reference states in the Zenodo archive gives the following inequalities for the pre-exchange states and final joint distributions:

\begin{equation}
 \begin{aligned}
 \Dtr(\rho^{\rm pre}_0,\rho^{\rm pre,ref}_0)&\le0.02725,\\
 \Dtr(\rho^{\rm pre}_1,\rho^{\rm pre,ref}_1)&\le0.02969,
 \end{aligned}
 \label{eq:prefixbound}
\end{equation}
\begin{equation}
 \begin{aligned}
 \TV(P_0,P_0^{\rm ref})&\le0.03441,\\
 \TV(P_1,P_1^{\rm ref})&\le0.03675.
 \end{aligned}
 \label{eq:outputbound}
\end{equation}
The state comparisons include correlations between the source, memory and motion.
\end{theorem}

Table~\ref{tab:budget} gives the contributions to the readout error. Throughout the article, numerical bounds are displayed with conservative rounding; the calculations use the underlying exact values or enclosures supplied in the Zenodo archive.

We can also quantify motional restoration at the start of exchange. For each input $s$, project the two-mode state onto $\ket{\psi_s}_S\ket{0}_P$ and sum over the internal states. In the normalized reference the probabilities are approximately 0.9994570 and 0.9995263 for $s=0,1$, respectively. A projection probability changes by at most the trace distance, so Eq.~\eqref{eq:prefixbound} gives lower bounds of 0.97220 and 0.96983 for the corresponding model probabilities. Since the joint test requires both the original source state and a vacuum probe, these numbers also bound the source-state overlaps from below. The supplementary material gives the projection in the control basis.

The ideal exchange takes the recovered, phase-coherent source and
the probe vacuum as its input. At the start of exchange, the reduced
two-mode state in the model is within trace distance $0.04421$ of
$\ket{\psi_0}_S\ket{0}_P$ for input 0 and $0.04295$ of
$\ket{\psi_1}_S\ket{0}_P$ for input 1. These bounds follow from
Eq.~\eqref{eq:prefixbound} and the direct calculation of the reduced
reference distance in the supplementary material.

The bounds limit the change in outcome probabilities for any
measurement of the two motional modes. Applying the same ideal
exchange to the recovered and target states also preserves the
bounds on the part of the exchange error due to its input state.
The comparison for final joint fluorescence follows the full state,
including the internal memory, through the remaining operations.

The supplementary material derives the component inequalities and states the analytic and numerical assumptions for their evaluation. The computer-assisted bounds use the physical coefficients, controls and reference states in the Zenodo archive. Table~\ref{tab:reproduction} identifies the inputs for the propagation, RF transfer and readout calculations. AI assistance was used to explore intermediate derivations and develop verification code. The checks use the analytic inequalities in the supplement and recompute the bounds from the archived inputs with exact rational arithmetic or certified enclosures.

\begin{table}[!htbp]
\centering\small
\caption{Contributions to the error of the joint fluorescence distribution. The motional contribution includes the connection between the restored state and the reference for subsequent evolution.}
\label{tab:budget}
\begin{tabular}{lrr}
\toprule
Component & Input state 0 & Input state 1\\
\midrule
Optical propagation and matching boundaries & 0.03019 & 0.03253\\
Motion and matching between encoding and restoration & $1.789\times10^{-7}$ & $1.813\times10^{-7}$\\
Coherent RF record transfer & 0.001115 & 0.001115\\
Free motion, ramps and restoration matching & 0.0005968 & 0.0005968\\
Final counting and RF & 0.002504 & 0.002504\\
\midrule
\textbf{Total upper bound} & \textbf{0.03441} & \textbf{0.03675}\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[!htbp]
\centering\small
\caption{Inputs and calculations for the error budget and predictive gain. The Zenodo archive contains the model data and verification programs.}
\label{tab:reproduction}
\begin{tabularx}{\textwidth}{p{0.23\textwidth}XX}
\toprule
Quantity & Inputs & Calculation\\
\midrule
Optical and motional propagation &
Pulse amplitudes, model coefficients and reference states &
Reconstruct the reference trajectory and bound its residual and endpoint errors\\
RF transfer and photon counting &
RF controls, transition rates, counting windows and thresholds &
Bound coherent copying, readout RF transfer and photon-count errors\\
Switching and final statistics &
Finite-energy bounds and endpoint amplitudes &
Propagate switching coherences and compute joint probabilities and score bounds\\
Heating, dephasing and compensation &
Number moments and diagonal control shifts &
Bound the additional error for a given noise rate or light-shift mismatch\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{One optical reference for propagation and decay}

Perturbative elimination of weakly excited states can provide effective
Hamiltonians and decay operators for the slow ground-manifold dynamics
\cite{ReiterSorensen2012}. The comparison below additionally controls
the finite-time residual and the switching boundaries.

An off-resonant optical drive mixes a small excited-state amplitude into the ground-state motion. Let $\psi(t)$ be the corrected ground-state reference. The excited amplitude associated with it is $F\psi(t)$, giving the dressed reference $(\psi,F\psi)$. With real detunings the dressing map is $F=T_1+T_m+T_{3g}$. Its leading term $T_1$ is the optical coupling divided by the detuning. The term $T_m$ comes from commutators with the motional Hamiltonian and includes momentum, while $T_{3g}$ is the retained cubic correction. Incorporating radiative decay gives the complex-detuning map

\begin{equation}
 \begin{gathered}
 F_c=F+\delta,\qquad
 T_{1c,a}=\frac{b_a}{d_a+i\gamma},\\
 \delta_a=-\frac{i\gamma b_a}{d_a(d_a+i\gamma)},
 \qquad \gamma=\frac{\Gamma}{4\pi}.
 \end{gathered}
 \label{eq:complexgraph}
\end{equation}
The labels $a$ index the optical coupling terms, with coupling operators
$b_a$ and signed detunings $d_a$ in hertz. The leading excited amplitude balances the drive against detuning and decay. We bound the nonlinear corrections, motional terms and differences of recoil displacements on the same dressed reference used to compute the excited population.

For the normalized dressed state $v_c$ and
$\rho_c=\ket{v_c}\bra{v_c}$, let $h_c$ denote the component of the
effective non-Hermitian equation's residual orthogonal to $v_c$, and let
$p_e=\norm{\Pi_{\rm exc}v_c}^2$. Writing $\mathcal L$ for the full
time-dependent generator in Eq.~\eqref{eq:gksl}, the density-residual estimate is
\begin{equation}
 \tfrac12\norm{\mathcal L\rho_c-\dot\rho_c}_1
 \le 2\pi\norm{h_c}+\Gamma p_e.
 \label{eq:densityresidual}
\end{equation}
Its derivation retains the normalization term and the radiative
jump contribution. Integrating Eq.~\eqref{eq:densityresidual} thus accounts for emission during illumination. The supplementary material derives the normalized-state estimate and gives the nonlinear dressing correction and the
finite-input estimates on the infinite motional output space.

Optical beat terms contain motional displacement operators
$U_\eta=e^{i\eta Q_a}$, where $Q_a=a+a^\dagger$ is the active-mode
position quadrature and $\eta$ is the wave-vector difference in
oscillator units. A scalar multiple of the dressed reference vector
vanishes under $I-\ket{v_c}\bra{v_c}$, the projection onto its
orthogonal complement. The spatial remainder $U_\eta-I$ retains its full operator action in
the error estimate. We make the same scalar subtraction in the residual and in its momentum-weighted contribution.

\subsection{Optical coherence at pulse switches}

At a driven switch, summing the trace distance between successive optical
reference states includes the full instantaneous mismatch. Much of that
mismatch is coherence between the ground and optical excited manifolds,
which decays rapidly. We follow this coherence over the first $T=100\,\mathrm{ns}$ of the next driven segment, including the effects of the continuing drive and motion.

\begin{theorem}[Finite-energy optical boundary bound]
\label{thm:optical-boundary}
Let $\Phi_T$ be the completely positive and trace-preserving (CPTP)
propagator of the physical generator
on a control interval $[0,T]$. Consider a cross-manifold difference
$X_{\rm ge}=\ket u\bra w+\ket w\bra u$, where $u$ is a normalized ground vector
and $w$ is an excited vector of norm $d$. A bounded change of basis
$W(t)=e^{S_1(t)}$, with $S_1^\dagger=-S_1$ and $\norm{S_1}\le\sigma_W$, removes the
leading off-resonant coupling. In this basis choose a reference generator
$\mathcal L_0$ whose Hamiltonian is block diagonal in the two manifolds
and whose jumps are the original downward channels. Its evolution of
$X_{\rm ge}$ is $e^{-\lambda_ct}X_{\rm ge}(t)$, with $\lambda_c=\Gamma/2$ and $X_{\rm ge}(t)$ obtained by unitary
motion within the two blocks. Suppose the remaining generator difference
obeys
\begin{equation}
 \tfrac12\norm{(\widetilde{\mathcal L}_t-\mathcal L_{0,t})X_{\rm ge}(t)}_1
 \le\mathcal A+\mathcal B t,\qquad 0\le t\le T.
 \label{eq:switch-action}
\end{equation}
Here $\widetilde{\mathcal L}$ is the physical generator in that basis, including the Hamiltonian contribution from the time-dependent basis change $W(t)$.
The nonnegative constants $\mathcal A,\mathcal B$ account for residual optical
coupling, the transformed decay channels and finite-energy motional
action. Assume the generator difference admits the Duhamel identity
on these reference vectors with the integrable bound in Eq.~\eqref{eq:switch-action}. Then
\begin{equation}
 \begin{gathered}
 \begin{aligned}
 \tfrac12\norm{\Phi_T(X_{\rm ge})}_1
 &\le d(e^{-\lambda_cT}+2\sigma_W)\\
 &\quad+\mathcal A I_0+\mathcal B I_1,
 \end{aligned}\\
 I_0=\frac{1-e^{-\lambda_cT}}{\lambda_c},\qquad
 I_1=\frac{1-e^{-\lambda_cT}(1+\lambda_cT)}{\lambda_c^2}.
 \end{gathered}
 \label{eq:switch-contraction}
\end{equation}
\end{theorem}
\begin{proof}
Write $W_0=W(0)$, $W_T=W(T)$, and
$\delta_0=W_0^\dagger X_{\rm ge}W_0-X_{\rm ge}$.
Since $u\perp w$, $\|X_{\rm ge}\|_1=2d$. Moreover,
$\|W_0-I\|\le\|S_1(0)\|\le\sigma_W$, so
\[
 \tfrac12\|\delta_0\|_1
 \le\|W_0-I\|\,\|X_{\rm ge}\|_1
 \le2\sigma_Wd.
\]
Let $\widetilde\Phi(T,t)$ denote the true propagator in the
transformed basis and $\Psi(t,0)X_{\rm ge}=e^{-\lambda_ct}X_{\rm ge}(t)$ the reference
propagation. The initial-frame decomposition is
\[
 W_T^\dagger\Phi_T(X_{\rm ge})W_T
 =\widetilde\Phi(T,0)(X_{\rm ge}+\delta_0).
\]
Duhamel's identity then gives
\[
 \begin{aligned}
 W_T^\dagger\Phi_T(X_{\rm ge})W_T
 ={}&\widetilde\Phi(T,0)\delta_0+e^{-\lambda_cT}X_{\rm ge}(T)\\
 &+\int_0^T\widetilde\Phi(T,t)
 (\widetilde{\mathcal L}_t-\mathcal L_{0,t})\\
 &\hspace{3.6em}\times e^{-\lambda_ct}X_{\rm ge}(t)\,\dd t.
 \end{aligned}
\]
All terms acted on by $\widetilde\Phi$ are Hermitian.
Its trace-norm contraction, together with
$\|X_{\rm ge}(T)\|_1/2=d$ and Eq.~\eqref{eq:switch-action}, yields
\[
 \begin{aligned}
 \tfrac12\|\Phi_T(X_{\rm ge})\|_1
 &\le 2\sigma_Wd+de^{-\lambda_c T}\\
 &\quad+\int_0^T e^{-\lambda_c t}(\mathcal A+\mathcal Bt)\,\dd t.
 \end{aligned}
\]
Evaluating the two integrals proves the claim.
Trace-norm invariance under the final conjugation by $W_T$ completes
the comparison in the original basis.
\end{proof}
A positive energy operator bounds the momentum action on the
reference vectors in the full oscillator space, establishing the
state-dependent estimate in Eq.~\eqref{eq:switch-action}. Section~S8 of the supplementary material
gives explicit $\mathcal A,\mathcal B$ in terms of coupling, detuning,
displacement and energy bounds. The leading decay factor is below
$2.319\times10^{-6}$ for these values of $T$ and $\Gamma$. The other terms,
the diagonal population difference and all reference-state connections
remain in the complete bound. Subsequent common channels preserve it
for every final joint measurement.

The model uses piecewise-constant controls with ideal switches. Section~\ref{sec:noise-rates} discusses finite pulse rise and fall times. At the ends of the encoder and restoration stages we use the direct endpoint estimates. The decoder ends with a different optical boundary. During the first $10\,\mu\mathrm{s}$ of final readout the probe Hamiltonian is block diagonal in the ground and excited manifolds and the probe has only downward optical jumps. Including the connections to the ground-state reference and the errors in its numerical construction gives accumulated optical boundary bounds below 0.007602 and 0.01058 for inputs 0 and 1.

Table~\ref{tab:boundary-comparison} compares two ways of bounding switches during encoding and restoration. Both calculations use the same $F_c$ reference, physical generator, inputs, continuous residuals, RF operations, motion and readout. Both use the same treatment of the decoder, including its readout interval. The direct endpoint comparison gives a negative lower bound on predictive gain. Following the decaying coherence makes that bound positive. In the Duhamel estimate, optical decay suppresses the initial mismatch, while finite-energy estimates control the drive and motional terms on the full oscillator space.

\begin{table}[!htbp]
\centering\small
\caption{Effect of the switching estimate for encoding and restoration, with identical controls and physical dynamics. Reference matching and the decoding bounds are unchanged.}
\label{tab:boundary-comparison}
\begin{tabular}{lrr}
\toprule
Quantity & Direct switch estimate & \shortstack[r]{First 100 ns\\after switching}\\
\midrule
Encoding/restoration switch bound, input 0 & 0.03930 & 0.006174\\
Encoding/restoration switch bound, input 1 & 0.04229 & 0.009153\\
Final distribution error, input 0 & 0.06753 & 0.03441\\
Final distribution error, input 1 & 0.06988 & 0.03675\\
\midrule
Lower bound on Brier gain & $-0.01396$ & $+0.02516$\\
\bottomrule
\end{tabular}
\end{table}

Between encoding and restoration we propagate the ideal copy and the simultaneous $10\,\mu\mathrm{s}$ of motion. The errors in matching to the restoration input are below $1.789\times10^{-7}$
and $1.813\times10^{-7}$. A constant internal phase rotation fixes the matched RF reference. Its value and pulse definition are given in the supplementary material. Transport from the $\mathsf{A}$
output to the subsequent nonoptical evolution is established through a
common finite-Hamiltonian evolution, using both endpoint residual
bounds. During probe control the known source phases act by a unitary on the source internal states. These steps complete the sum in
Table~\ref{tab:budget}.

\section{Certified predictive gain}
\label{sec:prediction}

We calculate the reference joint distribution from the same decoder endpoint used in the optical comparison. We normalize the reference amplitudes and sum over unobserved degrees of freedom. The supplementary material specifies the exact arithmetic used for this calculation. Figure~\ref{fig:joint} shows the resulting joint distributions. The bright-probe probabilities are

\begin{equation}
 \begin{aligned}
 P^{\rm ref}_0(Y=1)&\simeq0.4897,\\
 P^{\rm ref}_1(Y=1)&\simeq0.1368.
 \end{aligned}
 \label{eq:ymarginals}
\end{equation}
The reference gap is
$\Delta_{\rm ref}\simeq0.3529$.
The equal-prior mixture has $p_{\rm ref}\simeq0.3133$.

\begin{figure}[!htbp]
 \centering\includegraphics[width=\linewidth]{fig02_joint_law.pdf}
 \caption{Reference joint distributions calculated from the endpoint amplitudes.
 The two panels on the left show the distributions for each input, and the panel on the right shows their equal-prior mixture. Entries are rounded for display.
 All outcomes, including the small wrong-record probabilities, enter the
 prediction score.}
 \label{fig:joint}
\end{figure}

The fixed predictor uses double-precision approximations to the ideal
probabilities $5/16\pm\sqrt2/8$ from Eq.~\eqref{eq:idealresponse}:
\begin{equation}
 \begin{aligned}
 q_0&\simeq0.4893,\\
 q_1&\simeq0.1357.
 \end{aligned}
 \label{eq:policy}
\end{equation}
The supplementary material gives the two exact coefficients used to score every trial. The reference and optimal
constant-prediction losses are approximately $0.3680$ and $0.4303$, respectively. Thus
\begin{equation}
 G_{\rm ref}\simeq0.06228.
 \label{eq:nominalgain}
\end{equation}
We apply these coefficients to the joint counts from the model as well.

\begin{proposition}[Record-based prediction robustness]
\label{prop:robustness}
Let $\TV(P_s,P_s^{\rm ref})\le\eps_s$, and set
$\bar\eps=(\eps_0+\eps_1)/2$. For the prediction rule in
Eq.~\eqref{eq:policy},
\begin{align}
 G(P;q)&\ge G_{\rm ref}-C_{\rm ref}\bar\eps-2\bar\eps^2,
 \label{eq:robustgain}\\
 C_{\rm ref}&\simeq0.9723,\nonumber\\
 \Delta(P_0,P_1)&\ge\Delta_{\rm ref}-\eps_0-\eps_1.
 \label{eq:robustgap}
\end{align}
Here $C_{\rm ref}$ is the exact range of the four score coefficients
defined in the proof.
The constant baseline in $G(P;q)$ is the optimum for the actual mixture $P$.
\end{proposition}

\begin{proof}
With $p=P^{\rm ref}(Y=1)$ define
$f(m,y)=2[(p-y)^2-(q_m-y)^2]$.
If $p'=P(Y=1)$, the exact risk identity gives
\[
 \begin{aligned}
 G(P;q)={}&G(P^{\rm ref};q)-2(p'-p)^2\\
 &+\sum_{m,y}(P-P^{\rm ref})(m,y)f(m,y).
 \end{aligned}
\]
The TV distance between the mixture laws is at most $\bar\eps$. Hence the expectation of $f$
changes by at most $(\max f-\min f)\bar\eps$, and
$\abs{p'-p}\le\bar\eps$. Exact comparison of the four score coefficients
gives $\max f-\min f=C_{\rm ref}$. The total variation bound limits the probability difference for each event, giving
$P_0(Y=1)-P_1(Y=1)\ge\Delta_{\rm ref}-\eps_0-\eps_1$.
The same bound holds for the absolute gap.
\end{proof}

Applying the underlying bounds in
Theorem~\ref{thm:implementation} gives
\begin{equation}
 \boxed{\begin{aligned}
 G(P;q)&\ge0.02516,\\
 \Delta(P_0,P_1)&\ge0.2817.
 \end{aligned}}
 \label{eq:mainresult}
\end{equation}
The mean readout-distribution error is bounded by approximately 0.03557. For comparison, a common error upper bound of 0.04 for both input states still gives a gain lower bound
above 0.02018. The curve in Fig.~\ref{fig:budget}(b) shows how
the fixed score degrades with an assumed joint-distribution error.

\begin{figure}[!htbp]
 \centering\includegraphics[width=\linewidth]{fig03_budgets_and_gain.pdf}
 \caption{Error bounds before exchange and at readout, and their effect on predictive gain.
 (a) Error contributions for each input state. Dashed lines mark illustrative error levels of 3\% before exchange and 4\% at readout; they are reference levels for comparing the error allowances in the supplementary material. The connection between encoding and restoration is included.
 (b) The sufficient record-based gain bound
 $G_{\rm ref}-C_{\rm ref}\bar\eps-2\bar\eps^2$. The marked point uses the
 readout error bounds from panel (a).}
 \label{fig:budget}
\end{figure}

\section{Phase-insensitive measurements on independent replicas}
\label{sec:comparison}

Position and phonon-number measurements give the same distributions for the two source states. The same conclusion holds for any joint measurement on $n$ independently prepared replicas with conjugation-invariant effects. Let $\mathsf X$ be its record and assume that the replicas and the eventual probe outcome $Y$ are conditionally independent given the common input label $s$. With $\mathcal K_n$ denoting conjugation in the product Fock basis, the measurement effects at the input time satisfy
\begin{equation}
 \begin{gathered}
 \mathcal K_n\mathsf F_{\mathrm{cmp}}(B)\mathcal K_n=\mathsf F_{\mathrm{cmp}}(B)
 \\
 \text{for every outcome set }B.
 \end{gathered}
 \label{eq:realPOVM}
\end{equation}
This condition also allows common classical postprocessing of the outcomes. Since $\ket{\psi_1}=\mathcal K_1\ket{\psi_0}$, it gives the same law of $\mathsf X$ for both inputs. Conditional independence then gives $\mathsf X\perp Y$ in the mixture, so every prediction $\widehat p(\mathsf X)$ satisfies
\begin{equation}
 \mathbb E\,2[\widehat p(\mathsf X)-Y]^2
 =2p(1-p)+2\mathbb E[\widehat p(\mathsf X)-p]^2.
 \label{eq:replicarisk}
\end{equation}
Consequently the best predictor in this class attains the constant
risk, and the certified gain in Eq.~\eqref{eq:mainresult} also applies
against this class.

Equation~\eqref{eq:realPOVM} characterizes the measurements whose effects are insensitive to this phase sign, including any preceding evolution. The baseline quantifies the information absent from these measurements; the coherent protocol additionally retains the source motion for its later interaction. The supplementary material also treats approximate symmetry. If the two laws of $\mathsf X$ differ by at most $d_{\rm info}$ in total variation and $\mathsf X\perp Y\mid s$, the best gain over a constant prediction is at most $\Delta^2d_{\rm info}/2$. For measurements made on an approximate reference at the same instant, trace-distance contraction bounds the change in the description law. A joint measurement on $n$ replicas requires the corresponding $n$-copy bound.

\section{Verification and physical interpretation}
\label{sec:discussion}

The two readout quantities in Eq.~\eqref{eq:mainresult} can be tested with the same joint counts. Comparing the two preparations measures how strongly the probe responds to the sign of the source coherence. Grouping the outcomes by memory value measures how well the early record predicts the final probe. The pre-exchange state comparison separately constrains the source, probe and memory just before resonant exchange.

Theorem~\ref{thm:optical-boundary} applies to other pulse sequences when a bounded change of basis separates a decaying ground--excited coherence and the continuing drive and motion satisfy Eq.~\eqref{eq:switch-action}. Application to a new sequence uses coupling and energy bounds along its reference trajectory. Here the reference uses 18 motional levels for the actively controlled oscillator and 8 for the other (spectator) oscillator. The displacement operators and residuals act on the full oscillator output space. The error budget includes normalization, ground- and excited-state corrections, and matching of adjacent reference states (Table~\ref{tab:reproduction}).

\subsection{Heating and phase-diffusion tolerances}
\label{sec:noise-rates}

Motional heating and phase diffusion can limit this task because the
probe response depends on the transferred coherence. Consider additional independent Markovian noise on the
two axial modes, with generator
\begin{equation}
 \Delta\mathcal L=\sum_{j=S,P}\left[
 \gamma_{\rm h}\{\mathcal D[a_j]+\mathcal D[a_j^\dagger]\}
 +\kappa\mathcal D[N_j]\right],
 \label{eq:noise-generator}
\end{equation}
where $N_j=a_j^\dagger a_j$ and
$\mathcal D[L]\rho=L\rho L^\dagger-\{L^\dagger L,\rho\}/2$.
Here $\gamma_{\rm h}$ is the heating rate in quanta per second for an isolated
mode, and $\kappa$ sets the number-dephasing rate. For pure number
dephasing of an isolated mode the $\ket0$--$\ket3$ coherence decays with
$T_{2,03}=2/(9\kappa)$.

The numerical reference trajectories give second and fourth number
moment integrals for the post-restoration wait, the resonant exchange,
and the final probe phase wait (357.65 $\mu$s in total). In the supplementary material we extend the nonoptical comparison to include
Eq.~\eqref{eq:noise-generator} during these three static-frequency
intervals, using the original generator for the other operations.
Normalized reference paths and trace-norm contraction give the following sufficient positive-gain condition (rates in ${\rm s}^{-1}$), using the common normalization bound $m_*=0.999$:
\begin{equation}
 10^{-3}(2.48202\gamma_{\rm h}+1.85044\kappa)
 \le 0.02172925.\label{eq:rate-gain}
\end{equation}
The supplementary material also derives the stricter allowances associated with the illustrative 3\% pre-exchange and 4\% readout error levels. For example, $\gamma_{\rm h}=1\,\mathrm{s}^{-1}$ per mode and $\kappa=0$ give $G\ge0.02238$. At $\gamma_{\rm h}=2.5\,\mathrm{s}^{-1}$
the gain remains at least 0.01816. With pure dephasing alone, positive gain
is certified for $T_{2,03}>19.0\,\mathrm{ms}$ under the same interval
restriction. At $2.5\,\mathrm{s}^{-1}$, a single isolated mode
gains only about $8.94\times10^{-4}$ quanta over the
$357.65\,\mu\mathrm{s}$. The estimates are sufficient worst-case bounds: they add the possible errors without assuming cancellation. An apparatus can therefore satisfy the physical prediction criterion even outside these sufficient ranges; its actual tolerance is determined by its dynamics.

For heating over the entire sequence before counting, suppose the time-RMS number $\bar n_{\mathrm{rms}}$ is at most three for each axial mode and preparation, including the driven stages and ramps. Under this moment condition, positive gain is certified for a heating rate below $2.462\,\mathrm{s}^{-1}$ per mode. With the corresponding fourth-root moment bounded by three, pure number dephasing allows positive gain when $T_{2,03}>0.117\,\mathrm{s}$. The tighter illustrative error levels and their associated conditional allowances are given in the supplementary material.

Heating depends on the trap architecture. Jain \emph{et al.} measured an axial heating rate of $0.088(9)$ quanta/s for a single $^9\mathrm{Be}^+$ ion in a cryogenic Penning micro-trap \cite{Jain2024Penning}. Brown \emph{et al.} reported 500--2000 quanta/s in their 4.2 K separate-well $^9\mathrm{Be}^+$ experiment \cite{Brown2011}. These measurements span the sufficient heating threshold by several orders of magnitude. They illustrate how strongly heating depends on the trapping architecture, and give context for the target rate rather than a measurement of the proposed device. The $70.18\,\mu\mathrm{m}$ separation sets the exchange coupling in our model. Electrode noise and axial frequency are practical design parameters; a measurement of both axial modes at their operating frequencies provides the direct experimental comparison with the derived allowances.

In the separable counting model, trace-preserving motion-only noise during readout leaves the label statistics unchanged. During encoding, RF transfer and restoration, magnetic-field fluctuations shift the logical transition frequencies. At the nominal field, diagonalization of the ground hyperfine
Hamiltonian gives first-order slopes of about $-4.74$ and
$-15.51\,\mathrm{Hz/nT}$ for the two logical transition frequencies.
For scale, a quasistatic $1\,\mathrm{nT}$ offset acting on the more
sensitive coherence for $630.4\,\mu\mathrm{s}$ corresponds to a free
relative phase of about $0.0614\,\mathrm{rad}$. The shortest constant-amplitude segment lasts $454.5\,\mathrm{ns}$. The switch estimate resolves a $100\,\mathrm{ns}$ interval and therefore identifies the time scale at which measured optical rise and fall profiles matter. Section~\ref{sec:apparatus} collects the additional requirements for an apparatus-level comparison.

\subsection{Sensitivity to diagonal compensation}
\label{sec:compensation-allowance}

Suppose the realized optical Hamiltonian differs from the benchmark
only by a diagonal mismatch $D_c(t)$ in hertz, with the same jumps.
If its spectral width is at most $w$ throughout the illuminated
intervals, channel contraction gives an additional half trace-norm
error at most $\pi w T_{\rm opt}$. The optical durations are 174.55
$\mu$s before exchange and 261.82 $\mu$s before counting. Assigning the full remaining gain allowance to this mismatch gives a sufficient spectral-width limit of 26.4 Hz. The supplementary material also gives the limits associated with the illustrative state and readout error levels.

A less conservative estimate can use the population on uncompensated
ground states. Evaluating the compensation matrices for the
121 segments gives an integrated norm action of at most 94.89 if
compensation is simply omitted outside the logical pairs. A model
with exact logical shifts and one common shift for the remaining
ground states, chosen at their midpoint in each segment, reduces
the dimensionless bound on the integrated norm to 0.1975.
For arbitrary full-model trajectories, the corresponding sufficient population targets for positive gain are 0.0121 for midpoint compensation and below $5.24\times10^{-8}$ for outright omission.

For the midpoint model we can instead bound the perturbation directly on the existing normalized dressed reference. Along this normalized reference, the nonlogical ground-state population averaged with weights proportional to the mismatch strength and segment duration is below $1.49\times10^{-7}$ before exchange and $1.30\times10^{-7}$ over all optical segments. We add the continuous commutator residual and the change in propagation of the original boundary differences during the first 100 ns of each driven interval. The supplementary material proves the resulting estimate. The additional errors are below $6.63\times10^{-5}$ before exchange and $7.09\times10^{-5}$ at final readout. The two pre-exchange trace-distance bounds are 0.027314 and 0.029756, and the final total variation bounds are 0.034472 and 0.036813. The bright-probe contrast and Brier gain remain at least 0.28162 and 0.02508. The joint restoration probabilities are at least 0.97214 and 0.96977. For this pulse sequence, the calculated shifts of the logical levels and one common midpoint for the other ground levels in each segment suffice to retain certified restoration and positive prediction gain. An isolated logical transition can represent a known differential shift by a drive detuning and the associated rotating-frame phase. During $\mathsf{A}$, the two Stokes frequency offsets adjust the Raman detunings within the two logical pairs. The midpoint bound uses the specified shifts of all four logical levels, including the offsets between the two pairs and relative to the other levels. The spectral-width bound above controls the error when an implementation changes only the diagonal shifts and retains the same jumps.

\subsection{From the axial model to an apparatus}
\label{sec:apparatus}

The bounds describe the fixed axial generator, including the nominal common optical linewidth and ideal pulse switches. They provide quantitative requirements for experimental realization. Applying the short-window comparison to finite pulse edges requires the measured drive profile in the propagator and boundary estimate. Field noise enters through the logical detunings and pulse timings, and the compensation-field design for simultaneous Raman tones must account for cross-tone couplings, common detuning, leakage and additional scattering. Radial motion, preparation and calibration errors enter the full apparatus budget. The full-duration motional noise allowances additionally use the moment conditions given above. These conditions and the positive-gain allowance specify the comparisons needed for a calibrated two-ion experiment.

\section{Conclusion}

The sequence studied here links a record of motional phase to a subsequent physical interaction. At the start of Coulomb exchange, the joint probabilities for restoration of the source and vacuum of the probe are bounded below by 0.97220 and 0.96983. The final probe contrast is at least 0.2817, and the reduction of the mean Brier loss is at least 0.02516. Optical-coherence decay at pulse switches is central to establishing these bounds with the same controls. The simpler midpoint compensation retains a gain of at least 0.02508. These results establish how internal memory, restored motional coherence and a later fluorescence response can be assessed together in a driven axial open system, and identify measurable quantities for an experimental test.

\section*{Supplementary material}
The supplementary material (\texttt{Supplementary\_Material.pdf}) gives the protocol, model and proofs. The trace-distance verification code accompanies the supplement.

\section*{Preprint disclosure}
A preprint of this manuscript was deposited on Zenodo on 1 December 2026, together with the reproducibility materials (version~1, \href{https://doi.org/10.5281/zenodo.24727225}{\nolinkurl{10.5281/zenodo.24727225}}). The present journal submission is based on that preprint.

\section*{Acknowledgements}
\noindent\textbf{Funding.}
This research received no external funding.
\par\noindent\textbf{Competing interests.}
The author declares no competing interests.
\par\noindent\textbf{Author contribution.}
Rongzhen Dai directed the research and takes responsibility for the derivations, code, references and scientific conclusions in the final manuscript. ORCID: \href{https://orcid.org/0009-0005-7165-0080}{0009-0005-7165-0080}.
\par\noindent\textbf{AI use.}
OpenAI ChatGPT and Codex assisted with developing and checking mathematical derivations, developing Python code, drafting parts of the manuscript and editing the text. DeepSeek, through PaperQA, assisted with literature screening and checking claims against source documents. The derivations and numerical bounds can be checked against the proofs, scripts and inputs provided with the article. The author reviews the AI-assisted material and takes responsibility for the manuscript and its scientific conclusions.

\section*{Data availability statement}
The pulse amplitudes and durations, model coefficients, reference amplitudes, figure data and verification programs are in \texttt{ESM\_2.zip} on Zenodo version~1 (\href{https://doi.org/10.5281/zenodo.24727225}{\nolinkurl{10.5281/zenodo.24727225}}). Its README lists the scripts for checking the bounds on dynamical and readout errors, the prediction scores, and the noise and compensation tolerances. The supplementary material gives the corresponding inequalities and numerical conventions.

The two-mode trace-distance verification script is in \texttt{Trace\_Distance\_Check.zip} on Zenodo version~2 (\href{https://doi.org/10.5281/zenodo.24883930}{\nolinkurl{10.5281/zenodo.24883930}}). It uses the pre-exchange checkpoint in the version~1 data archive.

\FloatBarrier
\setlength{\bibsep}{2pt}
\renewcommand{\bibfont}{\small}
\providecommand{\newblock}{}

\clearpage
\begingroup
\setcounter{section}{0}
\setcounter{subsection}{0}
\setcounter{subsubsection}{0}
\setcounter{equation}{0}
\setcounter{table}{0}
\setcounter{figure}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsection}{sup.\arabic{section}}
\renewcommand{\theHsubsection}{\theHsection.\arabic{subsection}}
\renewcommand{\theHtable}{sup.\arabic{table}}
\renewcommand{\theHfigure}{sup.\arabic{figure}}
\renewcommand{\theHequation}{sup.\arabic{equation}}
\setcounter{equation}{0} \renewcommand{\theequation}{S\arabic{equation}}
\setcounter{table}{0} \renewcommand{\thetable}{S\arabic{table}}
\setcounter{figure}{0} \renewcommand{\thefigure}{S\arabic{figure}}
\setcounter{theorem}{0} \renewcommand{\thetheorem}{S\arabic{theorem}}
\setcounter{proposition}{0} \renewcommand{\theproposition}{S\arabic{proposition}}
\setcounter{lemma}{0} \renewcommand{\thelemma}{S\arabic{lemma}}
\setcounter{corollary}{0} \renewcommand{\thecorollary}{S\arabic{corollary}}
\setcounter{definition}{0} \renewcommand{\thedefinition}{S\arabic{definition}}
\setcounter{remark}{0} \renewcommand{\theremark}{S\arabic{remark}}

\begin{center}{\Large\bfseries Supplementary Material: Coherent records of motional phase with certified predictive gain in trapped ions\par}\vskip1em Rongzhen Dai\par Independent Researcher, Yangzhou, Jiangsu, China\par\texttt{dairongzhen3@gmail.com}\par ORCID: 0009-0005-7165-0080\end{center}

\begin{center}Protocol and proofs\end{center}
\noindent The fixed control sequence writes a motional phase record in the source ion and reads it together with the probe at the end of the experiment. This supplement derives the statistical gain and bounds the error accumulated during encoding, restoration, exchange, decoding and readout. We use one normalized reference for each preparation and the energy and domain hypotheses given below. The Zenodo archive (version~1, \href{https://doi.org/10.5281/zenodo.24727225}{\nolinkurl{10.5281/zenodo.24727225}}) provides the controls, model coefficients and algorithms for reproducing the component bounds in \texttt{ESM\_2.zip}.
\begingroup
\small
\setlength{\cftbeforesecskip}{4pt}
\noindent Supplementary sections and proofs follow.
\endgroup
\clearpage
\section{Protocol, physical model, and final fluorescence measurement}
\label{sup:sec:si-protocol}

\paragraph{Notation.}
The source encoder $\mathsf{E}$ and probe decoder $\mathsf{D}$ surround the source restoration sequence, denoted by $\mathsf{A}$. The RF operation $U_{\rm cp}$ writes the memory before restoration. The logical register is $\mathsf Q$, the active and spectator
position quadratures are $Q_a,Q_b$, and the physical relative coordinate
is $\xi=x_S-x_P$. The optical excited and ground projectors are
$\Pi_{\rm exc},\Pi_{\rm g}$; $P$ denotes a finite motional input support.
The ions have equilibrium separation $d_{\mathrm{eq}}$. The interaction smoothing length is $\ell_{\rm sm}$, and $\bar n_{\mathrm{rms}}$ bounds the time-RMS occupation.
For the classical comparison, $\mathsf X$ denotes the complete baseline record,
$\mathsf F_{\mathrm{cmp}}(B)$ its measurement effects, and $\mathcal K_n$
complex conjugation. The readout RF exchange is $W_{\rm ro}$; the
optical basis transformation is $W=e^{S_1}$, with coherence-decay rate
$\lambda_c=\Gamma/2$. The preparation $s$ is a realization of the random
preparation label $Z$, with sign $\sigma=(-1)^s$. Ramp and RF normalized
times are $u_{\rm r}$ and $u_{\rm RF}$; $\kappa_{\rm sb}$ is the
carrier/sideband flag. Other local quantities are defined on first use.

\subsection{Inputs, internal encoding, and retained systems}
\label{sup:sec:si-inputs}

The two preparations of the source oscillator are
\begin{equation}
 \ket{\psi_s}_S=\frac{\ket{0}_S+i(-1)^s\ket{3}_S}{\sqrt{2}},
 \qquad s\in\{0,1\}.
 \label{sup:eq:si-source-inputs}
\end{equation}
The probe oscillator initially occupies its high-frequency vacuum.
Both ions initially occupy the internal state denoted by $g_0$.
Both preparations evolve under the same controls.
The nominal protocol retains both motional systems and the source internal
degrees of freedom until the final measurement.

For the source, the logical control spin $\mathsf Q$ and memory $M$ are embedded
in four of the twelve ground-manifold states of the magnesium
model:
\begin{equation}
 \begin{array}{c|cccc}
 (\mathsf Q,M)&(g,0)&(e,0)&(g,1)&(e,1)\\ \hline
 \text{physical label}&g_0=(3,1)&e_0=(2,1)&g_1=(3,2)&e_1=(2,2).
 \end{array}
 \label{sup:eq:si-logical-embedding}
\end{equation}
The pairs label the adiabatic hyperfine branches $(F,m_F)$ at the model
magnetic field. Thus $\mathsf Q\otimes M$ describes a four-dimensional
logical subspace of the twelve-dimensional ground manifold. The symbols
$e_0,e_1$ denote hyperfine ground states; optical excitation occupies a
separate thirty-six-dimensional manifold. The probe uses $g_0,e_0$ for its
logical spin. Its initialized spin may be carried throughout, although it
first enters the reference tensor explicitly just before $\mathsf{D}$.

The source encoder $\mathsf{E}$ transfers the relevant motional phase information
to $\mathsf Q$. The ideal coherent writing operation is
\begin{equation}
 U_{\rm cp}=\ket{g}\bra{g}_{\mathsf Q}\otimes I_M
   +\ket{e}\bra{e}_{\mathsf Q}\otimes(-iX_M),
 \qquad
 U_{\rm cp}\ket{g,0}=\ket{g,0},\quad U_{\rm cp}\ket{e,0}=-i\ket{e,1}.
 \label{sup:eq:si-copy}
\end{equation}
In particular, the $e$ branch retains $\mathsf Q=e$. The restoration sequence
$\mathsf{A}$ acts coherently in both memory sectors; its ideal target returns
$\mathsf Q$ to $g$, while the reference and error analysis retain the actual
amplitudes in both $\mathsf Q$ states. The source spin, memory, and motion
remain quantum degrees of freedom throughout encoding, restoration,
and the subsequent probe interaction.

At the probe decoder entrance, the intended event is the phase-selective
effect
\begin{equation}
 E_{Y=1}^{\rm target}=\ket{\psi_1}\bra{\psi_1}
 \quad\text{on }\operatorname{span}\{\ket{0},\ket{1},\ket{2},\ket{3}\},
 \qquad \ket{\psi_1}=\frac{\ket{0}-i\ket{3}}{\sqrt2}.
 \label{sup:eq:si-D-target}
\end{equation}
With the probe spin initialized in $g_0$, the four ordered design inputs
are $\psi_0,\psi_1,\ket{1},\ket{2}$, and the desired spin-$e_0$ effect
has matrix $\operatorname{diag}(0,1,0,0)$. The preceding phase wait aligns
the phase-sensitive probe test with this decoder frame. This final measurement
constraint fixes the binary spin label and leaves the final motional
state unrestricted. Equation~\eqref{sup:eq:si-D-target} defines the target
on the four-dimensional design space. The implemented event is assessed
through the actual $\mathsf{D}$ evolution followed by the final fluorescence measurement.

At the final decoder output, a reference tensor can be indexed as
$v[n_P,n_S,q_P,s,q_S,m]$. Its joint probabilities are obtained by summing
$|v[n_P,n_S,y,s,q_S,m]|^2$ over $n_P,n_S,q_S$ and normalizing once for each
preparation. This common normalization for each preparation preserves the relative
weights of all memory and measurement branches. Its norm defect is included
in the comparison with the physical state, which carries the source spin
throughout the evolution.

\subsection{Units, parameters, and the axial interaction}
\label{sup:sec:si-axial-model}

We use $h=2\pi\hbar$ for Planck's constant and $K=H/h$
for a Hamiltonian in hertz, so that $i\dot\Psi=2\pi K\Psi$.
The motional propagation also uses $\mathsf H=H/(\hbar\omega)=K/f$
and dimensionless time $\tau=\omega t$, where $\omega=2\pi f$.
Decay and counting generators have units ${\rm s}^{-1}$.
Table~\ref{sup:tab:si-parameters} gives the model parameter values. These
define the nominal model. The computation uses the exact stored control and model coefficients and rigorous enclosures of derived quantities. Except where exact definitions or a particular precision is needed to reproduce an inequality, displayed parameters are rounded for illustration and bounds are rounded conservatively. The full-precision values and numerical conventions are provided in the Zenodo archive.

\begin{table}[tb]
\centering
\small
\begin{tabular}{p{0.43\linewidth}p{0.49\linewidth}}
\hline
Quantity & Model value or convention \\ \hline
Ion mass $m$ & $4.14890\times10^{-26}\ {\rm kg}$ \\
Equilibrium separation $d_{\mathrm{eq}}$ & $70.1826\ \mu{\rm m}$ \\
Low and high axial frequencies & $f=1.1\ {\rm MHz}$; $rf=1.21\ {\rm MHz}$, $r=1.1$ \\
Low-frequency length $x_0$ & $\sqrt{\hbar/(2m\omega)}\simeq13.5603\ {\rm nm}$ \\
Interaction smoothing length $\ell_{\rm sm}$ & $1\ {\rm nm}$ \\
Nominal Raman displacement & $\eta_0^2=8/55$ \\
Magnetic field & $0.01095\ {\rm T}$ \\
Two logical Raman splittings & $1711.11564$, $1600.62918\ {\rm MHz}$ \\
Nominal record-copy RF frequency & $55.21470\ {\rm MHz}$ \\
Fine-structure parameter and pump offset & $2.75\ {\rm THz}$; half of this value \\
Optical population decay rate & $\Gamma=2\pi(41.3\times10^6)\ {\rm s}^{-1}$ \\
Photon collection probability & $\eta_{\rm det}=1/5$ \\
Detected bright signal and background & $150000\ {\rm s}^{-1}$ and $3500\ {\rm s}^{-1}$ \\
Pulse amplitude convention & $\nu_{\rm amp}(t)=f\alpha|u(t)|$, $\alpha=0.3/(2\sqrt{2})$ \\
Ramp and exchange parameters & $\lambda_{\rm ramp}=1/2$; $\theta=\pi/4$ \\
Pulse reference input dimensions & 18 active oscillator levels and 8 spectator levels \\ \hline
\end{tabular}
\caption{Parameters of the axial model. The two Raman
splittings identify the memory sectors. The full-precision parameter set is provided in the Zenodo archive.}
\label{sup:tab:si-parameters}
\end{table}

The nominal radiative linewidth $\Gamma=2\pi\times41.3\,\mathrm{MHz}$
is taken from the $^{25}\mathrm{Mg}^{+}$ entry in Table~I of
Ref.~\cite{sup:Ozeri2007}. That table defines the entry as the
$P_{1/2}$ natural linewidth. The model uses this nominal population decay rate for all 36 excited states.
Table~\ref{sup:tab:si-parameters} gives the remaining inputs and controls.

Let $\xi=x_S-x_P$ and $C_{\rm C}=e^2/(4\pi\epsilon_0)$. The physical motional
Hamiltonian is
\begin{align}
 H_m(t)&=\sum_{j=S,P}\left[\frac{p_j^2}{2m}
                  +\frac{m\Omega_j(t)^2x_j^2}{2}\right]+V_{\rm int},
 \label{sup:eq:si-motion-H}\\
 V_{\rm int}&=C_{\rm C}\left[
 \frac{\operatorname{erf}(|d_{\mathrm{eq}}+\xi|/(2\ell_{\rm sm}))}{|d_{\mathrm{eq}}+\xi|}
 -\frac1{d_{\mathrm{eq}}}+\frac{\xi}{d_{\mathrm{eq}}^2}-\frac{x_S^2+x_P^2}{d_{\mathrm{eq}}^3}\right].
 \label{sup:eq:si-soft-coulomb}
\end{align}
The kernel at $d_{\mathrm{eq}}+\xi=0$ is defined continuously as $1/(\sqrt{\pi}\ell_{\rm sm})$.
The constant subtraction is immaterial. The linear and local quadratic
counterterms specify the equilibrium and trap convention; the harmonic
traps remain separately in Eq.~\eqref{sup:eq:si-motion-H}. Forces and motion
commutators are evaluated for this complete potential. The smoothing
length regularizes the interaction kernel.

Expanding the point-Coulomb part in $\xi/d_{\mathrm{eq}}$ leaves the cross-quadratic term
$-2C_{\rm C}x_Sx_P/d_{\mathrm{eq}}^3$ and terms of degrees three through six. The
certificate bounds the remaining action of the exact smoothed potential
on its finite reference inputs, including the remote singular region of
the point expansion. The dimensionless remainder bound used there is
$6\times10^{-13}$. The bound includes the full output action of the
remainder on each finite reference input.

With $Q_a=a+a^\dagger$ and $Q_b=b+b^\dagger$ for the active and
spectator quadratures, the physical coordinate maps during the pulses are
\begin{equation}
 \begin{array}{c|cc|c}
 \text{stage}&x_S/x_0&x_P/x_0&\text{reference input support}\\ \hline
 \mathsf{E},\mathsf{A}&Q_a&r^{-1/2}Q_b&P_{18}^{S,\mathrm{low}}\otimes P_8^{P,\mathrm{high}}\\
 \mathsf{D}&r^{-1/2}Q_b&Q_a&P_{18}^{P,\mathrm{low}}\otimes P_8^{S,\mathrm{high}}.
 \end{array}
 \label{sup:eq:si-role-coordinates}
\end{equation}
Here $P_N$ projects onto levels $0,\ldots,N-1$. The relative coordinate
is always $x_S-x_P$, so interchanging the active and spectator oscillators changes the
signs of the odd mixed-polynomial terms. The residual bounds retain
all required action outside the finite reference supports.

The harmonic frequency ramps use invariant-based inverse engineering
of the Ermakov equation \cite{sup:Chen2010}. For a changing trap, the
coordinate scale is
$b(u_{\rm r})=r^{-1/2}+(1-r^{-1/2})(10u_{\rm r}^3-15u_{\rm r}^4+6u_{\rm r}^5)$,
$0\le u_{\rm r}\le1$, with the reversed schedule for an upward ramp.
Its duration is $\lambda_{\rm ramp}/f$.
In this frame, the harmonic generator is $N_S/b_S^2+N_P/b_P^2$
in dimensionless units, apart from a scalar, and the interaction uses
$x_j=x_0b_jQ_j$. This specifies the intended trap schedule through
$\Omega_j^2=\omega^2/b_j^4-\frac{d^2b_j/dt^2}{b_j}$.

\subsection{Optical Hamiltonian and compensation convention}
\label{sup:sec:si-optical-model}

The optical model retains twelve ground and thirty-six excited internal
states. Within each pulse segment the control amplitude is constant and the Hamiltonian in hertz has blocks
\begin{equation}
 K_{\rm opt}=\begin{pmatrix}
 G+K_m+C_g&B^\dagger\\ B&E+K_m+C_e
 \end{pmatrix},\qquad
 B=\sqrt{\nu_{\rm amp}}\sum_a e^{-i\phi_a(t)}B_a\otimes U_a,
 \quad U_a=e^{i k_{a,z}x_{\rm active}}.
 \label{sup:eq:si-full-optical-H}
\end{equation}
Here $G$ contains the ground energies. Writing $X_e$ for the unshifted
excited-state energies, $E=\operatorname{diag}(X_e-f_0)$ removes the
common pump offset. The motional operator $K_m=H_m/h$ is common to
both electronic manifolds. The matrices $B_a=z_aA_a$ are the fixed
dipole and amplitude coefficients. There is one pump and one Stokes tone for
$\mathsf{E},\mathsf{D}$, and one pump and two Stokes tones for $\mathsf{A}$. The nominal offsets are generated from
$f_0=1.375\ {\rm THz}$ and $f_{j+1}=f_0-\nu_{Q,j}+\kappa_{\rm sb} f$,
with $\kappa_{\rm sb}=0,1$ for carrier and red-sideband segments. The phases satisfy
$\dot\phi_a=2\pi(f_a-f_0)$ within each segment. Optical phases are continuous
through frequency switches; the prescribed complex control coefficient
can have its own phase jump.

Each beam uses its own wavevector, determined from its optical
frequency and fixed direction. The geometry fixes the nominal
pump--Stokes displacement to $\eta_0$. The nominal line-position input
$35669.31\ {\rm cm}^{-1}$ sets this geometry. Applying the axial model
to an apparatus requires separate budgets for this input uncertainty
and for radial dynamics.

The ground-state compensation is explicitly
\begin{equation}
 C_g=\nu_{\rm amp}C_2+\nu_{\rm amp}^2C_4,\qquad C_e=0.
 \label{sup:eq:si-optical-compensation}
\end{equation}
To specify $C_2$, let
$\Delta_{a,ej}=f_a+G_j-X_e$ and let division of a matrix by $\Delta_a$
mean entrywise division. Define
\begin{equation}
 M_{ab}=\tfrac12\left[
 A_b^\dagger(A_a/\Delta_a)+(A_b/\Delta_b)^\dagger A_a\right],
 \quad C_{ab}=z_a\overline{z_b}M_{ab},\quad
 C_2=-\operatorname{diag}\operatorname{Re}\sum_a C_{aa}.
 \label{sup:eq:si-C2-definition}
\end{equation}
These diagonal entries set the compensation on the twelve ground levels. For $\mathsf{E},\mathsf{D}$, $C_4=0$. For $\mathsf{A}$, its only nonzero entries
are
\begin{equation}
 (C_4)_{e_j e_j}=-\frac{2}{\nu_{Q,j}-\nu_{Q,1-j}}
 \left(\frac{J^{\rm at}_{e_jg_j}}{J^{\rm at}_{e_{1-j}g_{1-j}}}\right)^2,
 \qquad j=0,1,
 \label{sup:eq:si-C4-definition}
\end{equation}
where $J^{\rm at}$ is the ground spin matrix in the real atomic basis.
The Raman amplitudes are normalized to their intended transitions. The strength of a cross-branch drive therefore depends on the ratio of spin matrix elements in Eq.~\eqref{sup:eq:si-C4-definition}. Squaring that ratio and dividing by the frequency difference gives the fourth-order correction.
The benchmark model uses exact diagonal shifts on all twelve ground levels. Section~\ref{sup:sec:si-midpoint-certificate} certifies a variant with exact logical shifts and a common midpoint on the other ground levels. Section~\ref{sup:sec:si-compensation-allowance} quantifies additional tolerable residual shifts. The dressed reference retains higher powers of the compensation coefficients. Scalar-phase removal applies to the effective ground reference, and the physical comparison retains the spatial dependence of Stokes--Stokes beats.

Spontaneous emission is modeled by resolved downward channels, normalized
so that $\sum_\nu L_\nu^\dagger L_\nu=\Gamma \Pi_{\rm exc}$ exactly.
Each may carry a unitary motional recoil. The common population rate is
$\Gamma=2\pi\times41.3\ {\rm MHz}$; hence the complex optical denominator
uses $\Gamma/(4\pi)=20.65\ {\rm MHz}$ in hertz. The dressed-state construction,
continuous residuals, and switching comparison all use this same
Hamiltonian and emission model.

The resolved-channel normalization also applies to numerically computed dipole eigenvectors.
The superscript $\mathrm{num}$ distinguishes the fixed numerical coefficients from their ideal counterparts. If
$D_{\alpha,ge}^{\rm num}$ are the three Cartesian emission amplitudes,
set $c_e=\sum_{\alpha,g}|D_{\alpha,ge}^{\rm num}|^2$ and use
$L_{\alpha ge}=\sqrt{\Gamma}\,D_{\alpha,ge}^{\rm num}
\ket{g}\bra{e}\otimes U_{\alpha ge}/\sqrt{c_e}$.
Each squared amplitude and column normalization is interpreted exactly.
This definition retains every ground destination, including states
outside the logical encoding. Independent resolved channels form part
of the physical model.

\subsection{Time ordering and phase matching}
\label{sup:sec:si-timing}

The ordered operations are listed in Table~\ref{sup:tab:si-timing}. The
exchange-and-decoding stage begins after the post-$\mathsf{A}$ waiting
interval and the probe downward ramp, when both oscillators have the
low frequency. It includes the resonant interaction and probe decoding.

\begin{table}[tb]
\centering
\small
\begin{tabular}{p{0.62\linewidth}r}
\hline
Operation & Duration ($\mu{\rm s}$) \\ \hline
$\mathsf{E}$ source encoding (42 segments) & $87.2727$ \\
Coherent RF copy, simultaneous with motion & $10$ \\
$\mathsf{A}$ restoration in both memory sectors (37 segments) & $87.2727$ \\
Post-$\mathsf{A}$ free evolution & $20$ \\
Additional source phase wait $1/(6f)$ & $0.151515$ \\
Probe high-to-low trap ramp & $0.454545$ \\
Resonant Coulomb interaction & $337.460$ \\
Source low-to-high trap ramp & $0.454545$ \\
Reference tail removal and coordinate reordering & $0$ \\
Probe phase wait & $0.0401788$ \\
$\mathsf{D}$ probe decoding (42 segments) & $87.2727$ \\
Source and probe readout in sequence (worst case) & $420$ \\ \hline
\end{tabular}
\caption{Nominal protocol timing (displayed durations are rounded). Each optical stage lasts exactly $3/34375\ {\rm s}$. Tail removal is a numerical approximation to the reference state. The first $10\,\mu\mathrm{s}$ of the $420\,\mu\mathrm{s}$ readout is the source shelving swap $S_h$. It also provides the final dark interval for the optical boundary estimate.}
\label{sup:tab:si-timing}
\end{table}

Writing $\gamma_C=-C_{\rm C}/(m\omega^2d_{\mathrm{eq}}^3)$, the exchange duration is
$T_{\rm ex}=\theta/(\omega|\gamma_C|)$. The final phase wait is
\begin{equation}
 T_w=\frac{[\pi/2-3(\omega T_{\rm ex}+\pi)]\bmod 2\pi}{3\omega}.
 \label{sup:eq:si-phase-wait}
\end{equation}
On the selected modulus branch, $T_{\rm ex}+T_w=27/80000\ {\rm s}$.
The task before counting lasts exactly $8321/13200000\ {\rm s}$,
or approximately $630.379\ \mu{\rm s}$. The worst-case duration including serial readout
is approximately $1050.38\ \mu{\rm s}$, excluding preparation and apparatus
settling times. The RF copy runs concurrently with motion during
the ten-microsecond interval in Table~\ref{sup:tab:si-timing}.

Matching local optical frames requires an explicit RF phase. With
$T_{\mathsf{E}}=3/34375\ {\rm s}$ and $T_i=10\ \mu{\rm s}$, the interaction-frame
target amplitudes obey
\begin{equation}
 \frac{t_e}{t_g}=-i e^{2\pi i\beta},\qquad
 \beta=(G_{e_0}-G_{g_0})T_{\mathsf{E}}+(G_{e_1}-G_{g_0})T_i-80.
 \label{sup:eq:si-copy-phase}
\end{equation}
The last term is the integer accumulated red-frame phase of $\mathsf{E}$.
For the circular-RF family,
$R_\varphi=\operatorname{diag}(e^{-im_F\varphi})$ conjugates the entire
RF Hamiltonian and propagator. All driven couplings have $|\Delta m_F|=1$.
Consequently $e_0\to e_1$ acquires $e^{-i\varphi}$ while
$g_0\to g_0$ is unchanged. The specified output phase is achieved by
$\varphi\simeq4.78665$ radians, with the laser phases matched at the start of each optical stage. Unitary covariance preserves the record-copy
isometry error bound $0.00111439$.

This construction assumes a spatially uniform internal RF generator and
internal-state-independent motion, which commute during the interval.
After $\mathsf{A}$, known diagonal source phases remain on the carried $\mathsf Q,M$
columns. They commute with the common motion, probe-only $\mathsf{D}$, and ideal
diagonal memory effects. The initialized probe contributes only a scalar
free phase before $\mathsf{D}$. These phases are transported coherently.
Additional phase errors enter the comparison budget.

\subsection{Selected final readout}
\label{sup:sec:si-terminal-readout}

The final fluorescence measurement acts as follows. The ideal source effect for
$M=1$ has rank two,
$P^S_1=\ket{g_1}\bra{g_1}+\ket{e_1}\bra{e_1}$, whereas the cycling
bright state $b=(3,3)$ has rank one. The source therefore uses two
successive bright-state tests, with shelving state $a=(2,0)$.
Let $S_h=\operatorname{swap}(g_0,a)$ and
\begin{equation}
 U=\operatorname{swap}(g_1,b)S_h,\qquad
 V=\operatorname{swap}(e_1,b),\qquad
 W_{\rm ro}=\operatorname{swap}(g_1,b)\operatorname{swap}(e_0,g_1)S_h.
 \label{sup:eq:si-terminal-permutations}
\end{equation}
The RF drives for $U$ and $V$ act on the source alone, and the drive
for $W_{\rm ro}$ acts on the probe alone. In particular, the source's
$S_h$ pulse leaves the probe's $\ket{g_0}$ component unshelved until the
probe's own $S_h$ pulse. Applying both ideal shelving swaps to the
probe would return this component to $\ket{g_0}$ before its count
window and change the finite-counting effect. The readout error bound
below uses the individually addressed sequence.

Apply $U$, count for $80\ \mu{\rm s}$ with threshold four, and, only
after a dark outcome, apply $V$ and count for $160\ \mu{\rm s}$ with
threshold seven. Either bright outcome gives $M=1$. The probe uses $W_{\rm ro}$
and a $120\ \mu{\rm s}$ window with threshold five. Each elementary RF swap lasts $10\,\mu\mathrm{s}$. There are two swaps in $U$, one in $V$, and three in $W_{\rm ro}$. On the longer source branch, the three elementary swaps and two count windows take $(20+80+10+160)\,\mu\mathrm{s}=270\,\mu\mathrm{s}$. The probe then takes $(30+120)\,\mu\mathrm{s}=150\,\mu\mathrm{s}$. The worst-case serial readout duration is therefore $420\,\mu\mathrm{s}$.

The selected counting model adopts collection probability
$\eta_{\rm det}=1/5$, independent Poisson background
$b_{\rm bg}=3500\ {\rm s}^{-1}$, and a detected cycling-bright signal of
$150000\ {\rm s}^{-1}$. Thus $R_{bb}=750000\ {\rm s}^{-1}$ before
collection. The full $12\times12$ scattering matrix includes elastic
events and optical pumping. Its entries are stored double-precision
coefficients of the adopted weak-excitation, circularly polarized
model. To calculate the count distribution, we retain each scattered photon as a detected event with the exact probability $1/5$ and add the independent background counts.

Let $\mathcal C_j,\mathcal D_j$ denote the bright and dark completely
positive operations for a counting window. The effects are
\begin{align}
 F^S_1&=U^\dagger\left[\mathcal C_1^\dagger(I)
 +\mathcal D_1^\dagger\bigl(V^\dagger\mathcal C_2^\dagger(I)V\bigr)
 \right]U,\label{sup:eq:si-source-readout-effect}\\
 F^P_1&=W_{\rm ro}^\dagger\mathcal C_P^\dagger(I)W_{\rm ro},\qquad F^j_0=I-F^j_1.
 \label{sup:eq:si-probe-readout-effect}
\end{align}
The second test receives the unnormalized state following the first dark
outcome, retaining optical pumping and its correlations with the count record.
This fixed-rate counting model gives a joint logical-input
error at most $0.00196575$; the associated readout RF
comparison contributes $0.000537885$. The sum of the underlying bounds is below $0.00250363$. The RF operation that writes the record has its own earlier error bound.

The first operation after decoding is the source shelving swap $S_h$, the rightmost factor in $U$. The Raman fields are off during this $10\,\mu\mathrm{s}$ swap. For the probe, the model requires a Hamiltonian that acts separately in the ground and excited manifolds and permits only downward jumps. Its ground--excited coherence then decays as $e^{-\Gamma t/2}$. The boundary estimate treats the residual excited population and its radiative return to the ground manifold separately. At the end of the comparison, the logical readout bound applies to the matched, normalized ground-state reference.

\subsection{Recoil invariance of the final fluorescence measurement}
\label{sup:sec:si-terminal-recoil}

The readout model has a separable hertz Hamiltonian
$K_{\rm int}\otimes I+I\otimes K_m$ and independent resolved jumps
$L_\alpha=A_\alpha\otimes U_\alpha$, with $U_\alpha$ unitary on the
full motion space. Rates, photon detection probabilities $\eta_\alpha$,
and background rate $b_{\rm bg}$ are those of the internal model and
are independent of motion. RF operations act internally. For every
internal operator $X$,
\begin{equation}
 L_\alpha^\dagger(X\otimes I)L_\alpha
   =A_\alpha^\dagger X A_\alpha\otimes I,\qquad
 \mathcal G_{\rm full}^\dagger(X\otimes I)
   =\mathcal G_{\rm int}^\dagger(X)\otimes I.
 \label{sup:eq:si-recoil-algebra}
\end{equation}
The same identity holds for the recorded-jump map
$\mathcal J(\rho)=\sum_\alpha\eta_\alpha L_\alpha\rho L_\alpha^\dagger+b_{\rm bg}\rho$
and the no-record generator $\mathcal G-\mathcal J$.
The threshold count equations, including the absorbing bin $\ge k$,
therefore intertwine with partial trace over motion. Composition and
summation of unnormalized adaptive branches preserve this property.
Every final outcome has effect $F_{\rm int}\otimes I_{\rm mot}$,
even for initially entangled internal, motional, and external systems.
An interaction picture removes the common motional propagator from
the internal-effect equations.

More explicitly, for a threshold $k$ the count-resolved, unnormalized
states obey
\begin{align}
 \dot\rho_0&=(\mathcal G-\mathcal J)\rho_0,\nonumber\\
 \dot\rho_n&=(\mathcal G-\mathcal J)\rho_n+\mathcal J\rho_{n-1}
                 \quad(1\le n<k),\nonumber\\
 \dot\rho_{\ge k}&=\mathcal G\rho_{\ge k}+\mathcal J\rho_{k-1}.
 \label{sup:eq:si-count-register}
\end{align}
The final bin continues to evolve after reaching the threshold, preserving
the total probability. Applying the partial trace to every equation gives
the corresponding internal system with the same initial internal state.
The bright operation is the final bin, and the dark operation sums the
remaining bins. Their composition with the conditional RF operation
proves the statement for every outcome of the two-window strategy.
The background recorded-event map acts as the identity on the atomic
state, so its contributions cancel in the unconditional generator.

For the selected secular model,
$A_{ij}=\sqrt{R_{ij}}\ket{i}\bra{j}$ and the internal drift is diagonal.
Its adjoint preserves the diagonal algebra:
$(\mathcal G^\dagger d)_j=\sum_iR_{ij}(d_i-d_j)$.
Each RF transfer is a monomial unitary that permutes the basis states and may attach a phase to each. Conjugating a diagonal counting effect by such a transfer preserves diagonality.
Consequently the worst logical basis-state counting errors bound the
classical readout uniformly on coherent logical inputs. For these local
internal dynamics and resolved tensor jumps, the joint effects are
$F^S_m\otimes F^P_y\otimes I_{\rm mot}$. Final outcome probabilities
therefore depend only on the internal reduced state. Earlier scattering
is included in the full optical comparison before the motional interaction.

\subsection{Nonoptical residuals and endpoint transport}
\label{sup:sec:si-nonlight-transport}

The optical and motional comparisons use the same reference for both source inputs and both memory sectors. For $\mathsf{E}\to\mathsf{A}$, an ideal copy followed
by the full ten-microsecond motion is compared directly between the
reference endpoints. The interval-enclosed spectral reference includes matrix
formation, internal residuals, action outside the finite motional subspace, the
Gaussian remainder, time rounding, and endpoint formation. Normalizing
the two endpoints once gives trace-distance bounds
$1.78865\times10^{-7}$ and
$1.81278\times10^{-7}$ for $s=0,\,1$.
The boundary analysis already includes the differences between the spectral and tabulated optical endpoints at both ends.

The $\mathsf{A}$ endpoint used for subsequent motion is connected through a
common finite Hermitian effective propagator. Identical initial coefficients,
control coefficients, frequencies, and clocks establish that common
target.
The resulting normalized endpoint transport bounds are
$1.58042\times10^{-6}$ and
$1.57855\times10^{-6}$.
This finite-reference connection complements the optical residual
relative to the full physical evolution.

For this finite-endpoint comparison, the interval-enclosed spectral
propagation contributes its start, interior, end, exact-time, and
Gaussian-remainder terms. The differential-residual trajectory contributes
its finite differential residual and the differences between unnormalized endpoint vectors. The
triangle inequality through their common finite unitary target gives
the quoted endpoint differences. Comparing with the full oscillator dynamics also includes the action outside the finite motional subspace. The memory sectors are
combined before evaluating each preparation bound, preserving their
relative phase.

The bounds on the unnormalized vector errors for the post-$\mathsf{A}$ wait, downward
ramp, resonant exchange, upward ramp, source-tail removal, and final
phase wait are, respectively,
\begin{equation}
 \begin{aligned}
 (\delta_{\rm wait},\delta_{\rm down},\delta_{\rm exch})
   &=(2.51931\times10^{-7},\ 9.96580\times10^{-5},\
      6.21635\times10^{-6}),\\
 (\delta_{\rm up},\delta_{\rm tail},\delta_{\rm phase})
   &=(2.86585\times10^{-4},\ 2.02264\times10^{-4},\
      2.44997\times10^{-7}),
 \end{aligned}
 \label{sup:eq:si-nonlight-rows}
\end{equation}
where displayed values have been rounded upward. Their joint vector
bounds cover each source preparation separately. For an unnormalized
input $u$, reference $y$, and unitary evolution $V$,
\begin{equation}
 \Dtr\left(\frac{\ket{Vu}\bra{Vu}}{\norm{u}^2},
         \frac{\ket{y}\bra{y}}{\norm{y}^2}\right)
 \le\frac{\norm{Vu-y}}{\norm{u}},\qquad
 \Dtr(\rho,\sigma)=\tfrac12\norm{\rho-\sigma}_1.
 \label{sup:eq:si-nonlight-normalization}
\end{equation}
Dividing the full-precision vector bounds once by the lower bound on the input norm, $0.999999075$, converts them to trace-distance bounds. Adding the $\mathsf A$ endpoint contribution gives the bounds at the start of resonant exchange,
$0.000101491$ and $0.000101489$.
Through the entrance to $\mathsf{D}$, they are $0.000596800$ and
$0.000596798$. The latter already include the former.
The reference truncation carries its explicit tail cost. These action
bounds apply to the two prescribed source preparations.

\subsection{Component error bounds and their domains}
\label{sup:sp:inherited-definitions}

Table~\ref{sup:tab:inherited-definitions} distinguishes the quantities used
in the error budget. Matching the phases and endpoints as above puts the optical, motional, RF and counting comparisons on the same protocol.
The RF and counting bounds are uniform on their logical inputs;
the motional bounds include the full output action on the finite
reference vectors.

\begin{table}[ht]
\centering\small
\caption{Component bounds and their meanings. Later composition rows
include the earlier subtotals indicated in the text. The Coulomb action
and energy estimates enter the motion and boundary proofs. Displayed
upper bounds are rounded upward.}
\label{sup:tab:inherited-definitions}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.23\linewidth}p{0.26\linewidth}p{0.43\linewidth}}
\toprule
Quantity & Upper bound & Comparison and domain\\
\midrule
Coherent RF copy & $0.00111439$ &
Operator distance between the actual and ideal two-column isometries,
with the specified relative phase; arbitrary motional ancilla.\\
Final count and RF & $0.00250363$ &
Joint-output TV error on logical inputs, including conditional dark
branches and all readout transfers.\\
Nonoptical transport & $5.96800\times10^{-4}$ &
Largest trace-distance bound across the two input states from the $\mathsf{A}$ endpoint
connection through the entrance to $\mathsf{D}$; the earlier comparison time is
included in this bound.\\
Softened-Coulomb remainder & $6\times10^{-13}$ &
Finite-input action error after degree-six expansion, in units
$\hbar\omega$; includes the far region.\\
Positive reference energy &
$5.55548\times10^9\ \mathrm{Hz}$ &
Upper bound on $\langle u,K_+u\rangle$ for normalized
18-by-8 reference inputs; derived from finite-input coordinate bounds.\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Coherent copy and final fluorescence measurement.}
For the copy, put $u_{\rm RF}=t/T_{\rm RF}$, with $T_{\rm RF}=10\,\mu\mathrm{s}$.
The fixed 12-state circular-RF model has the dimensionless generator
$D+f_{\rm RF}(u_{\rm RF})C+f_{\rm RF}(u_{\rm RF})^2Z$,
where $f_{\rm RF}(u_{\rm RF})=1-\cos(2\pi u_{\rm RF})$,
$D=2\pi T_{\rm RF}\operatorname{diag}(E_i-\nu m_i)$,
$C=2\pi T_{\rm RF}\Omega X$, and
$Z=-2\pi T_{\rm RF}\chi\operatorname{diag}(m_i)$.
Here the fixed energy, coupling, carrier and chirp coefficients define
$E_i,X,\nu,\Omega,\chi$; $m_i$ is the magnetic quantum number.
The input columns are $g_0,e_0$, and the ideal output columns are
$g_0,-ie_1$ in the matched frames of the phase conditions. A midpoint
product with 32,768 intervals is compared with that isometry. Its
phase-aligned Frobenius discrepancy is at most
$1.44770\times10^{-4}$ and its vector propagation error is at most
$9.69616\times10^{-4}$. The sum of the underlying enclosures bounds the operator
distance by the first row of Table~\ref{sup:tab:inherited-definitions}.
The chosen constant RF phase transports this same bound between the
two optical frames.

For a threshold $k$, the counting calculation retains the 12 internal
states and the count register $c=0,\ldots,k$, with $k$ absorbing.
Its population generator is uniformized at
$\Lambda_{\rm cnt}=10^6\,\mathrm{s}^{-1}$:
\begin{equation}
 e^{t\mathcal L_k}
 =e^{-\Lambda_{\rm cnt} t}\sum_{n=0}^{400}
       \frac{(\Lambda_{\rm cnt} t)^n}{n!}\mathsf U_{{\rm cnt},k}^n+\mathcal R_k,
 \qquad \mathsf U_{{\rm cnt},k}=I+\mathcal L_k/\Lambda_{\rm cnt} .
 \label{sup:eq:si-count-uniformization}
\end{equation}
With the positive Poisson tail above 400 and the rounding error included, the source and probe effects contribute
$0.00184036$ and $0.000125389$,
respectively. Readout RF transfers contribute a further
$0.000537885$, by full 12-column comparisons with the required
basis permutations with arbitrary diagonal phases. The combined bound in the table uses the underlying enclosures. The conditional second
source count uses the unnormalized post-dark state. The coherent-copy
bound applies to the earlier RF operation.

\paragraph{Finite-input Coulomb remainder.}
Write $\widetilde{\xi}=(x_S-x_P)/d_{\mathrm{eq}}$, $\omega=2\pi\times1.1\,\mathrm{MHz}$, and
$r_x=x_0/d_{\mathrm{eq}}$, with $x_0=\sqrt{\hbar/(2m\omega)}$.
On the reference inputs with each mode index at most 23 and oscillator
scale factors no larger than one, repeated ladder actions give
$\|\widetilde{\xi}^kP\|\le\beta^k$ for $k\le20$, where
$4r_x\sqrt{43}<\beta=0.0052$. The bound retains all output levels. The parameters also give
$C_{\rm C}/(\hbar\omega d_{\mathrm{eq}})<4600$ and
$d_{\mathrm{eq}}/(\sqrt\pi\ell_{\rm sm})<40000$.
Splitting at $|\widetilde{\xi}|=d=0.1$, the degree-six expansion has remainder
\begin{equation}
 \left\|\frac{(V_{\rm int}-V_{\rm int}^{(6)})P}{\hbar\omega}\right\|
 \le4600\left[
   \frac{\beta^7+10^{-100}}{1-d}
   +\left(40000+\sum_{k=0}^{6}d^k\right)
       \left(\frac\beta d\right)^{20}\right]
 <6\times10^{-13}.
 \label{sup:eq:si-coulomb-remainder-definition}
\end{equation}
The first term bounds the near-region geometric and smoothing
remainders; the second controls the far region using a bound on
$\norm{\widetilde{\xi}^{20}P}$. Here $V_{\rm int}^{(6)}$ replaces only the softened kernel in
Eq.~\eqref{sup:eq:si-soft-coulomb} by its degree-six expansion; the constant,
linear and local quadratic subtractions cancel in the difference.
The bound controls the regularized-potential remainder on the finite
input support, with all output levels retained.

\paragraph{Coordinate action bounds and positive energy.}
Equation~\eqref{sup:sp:finite-input-coordinate-moments} bounds
$\norm{\widetilde{\xi}^{20}u}$ for normalized 18-by-8 reference inputs, including
arbitrary internal and ancilla coefficients. Thus $M_{20}^2$ bounds the
fortieth probability moment. Equation~\eqref{sup:sp:positive-potential-input-cap}
then controls the positive softened potential in both the near and far
regions. Completing the square gives the reference-energy bound
$E_u\le5.55548\times10^9\,\mathrm{Hz}$ in
Eq.~\eqref{sup:sp:positive-energy-input-cap} for these normalized reference inputs.

\paragraph{Duration of the optical segments.}
The shortest of the 42 encoding, 37 restoration and 42 decoding segments lasts $1/(2f)=1/(2\,200\,000)\,\mathrm{s}=454.545\ldots\,\mathrm{ns}$. Each of the three stages lasts $3/34375\,\mathrm{s}$. Each $100\,\mathrm{ns}$ interval used to bound a pulse switch treated by the short-window estimate therefore fits inside the following segment.

The reconstruction of the controls, motional error bounds and final fluorescence measurement is described in Sec.~\ref{sup:sp:reproduction}. Preparation errors, radial motion, additional heating or dephasing and uncertainties in optical, RF and detection parameters enter through the corresponding apparatus error budgets.

\section{Origin of the phase-sensitive probe contrast}
\label{sup:sp:ideal-exchange}

An ideal resonant exchange provides the design reference for the task
and fixed prediction rule.
Suppose an ideal record and reconstruction preserve
$\ket{\psi_\sigma}=(\ket0+\sigma i\ket3)/\sqrt2$, with
$\sigma=(-1)^s\in\{+1,-1\}$, on the source, while the probe starts in vacuum. In the notation of Eq.~\eqref{sup:eq:si-source-inputs}, $\ket{\psi_+}=\ket{\psi_0}$ and $\ket{\psi_-}=\ket{\psi_1}$.
Set $c_\theta=\cos\theta$ and $s_\theta=\sin\theta$.
Up to fixed frame phases, a number-conserving two-mode exchange acts as
\begin{equation}
 \ket{3,0}\longmapsto
 \sum_{k=0}^{3}\sqrt{\binom3k}
 c_\theta^{3-k}s_\theta^k e^{ik\vartheta}\ket{3-k,k}.
 \label{sup:sp:ideal-beamsplitter}
\end{equation}
The phase alignment absorbs the convention-dependent exchange phase
$\vartheta$.

Tracing out the source leaves probe populations
\begin{equation}
 P_P(0)=\frac{1+c_\theta^6}{2},\qquad
 P_P(k)=\frac12\binom3k c_\theta^{6-2k}s_\theta^{2k},
 \quad k=1,2,3.
\end{equation}
The only off-diagonal element produced from the vacuum--three-phonon
input coherence is
\begin{equation}
 (\rho_{P,\sigma})_{03}
 =-\sigma i e^{-3i\vartheta}\frac{s_\theta^3}{2},
 \qquad
 \abs{(\rho_{P,\sigma})_{03}}=\frac{\abs{s_\theta}^3}{2}.
 \label{sup:sp:ideal-coherence}
\end{equation}
For the task angle $\theta=\pi/4$, $s_\theta$ is positive.
The source label changes the sign of this probe coherence while leaving
every population in the preceding equation unchanged. A phase-selective
probe accesses this off-diagonal signal.

Choose the phase of the selective test
$\ket{\chi_\phi}=(\ket0+e^{i\phi}\ket3)/\sqrt2$ so that the
$\sigma=+1$ coherence contributes positively. Its probability is
\begin{equation}
 p_\sigma^*(\theta)
 =\frac{1+c_\theta^6+s_\theta^6}{4}
       +\sigma\frac{s_\theta^3}{2}.
 \label{sup:sp:ideal-probability}
\end{equation}
The probe phase wait brings this test to the
$\ket{\psi_-}$ decoder frame. The intended final spin effect selects
that direction and rejects the other directions in the ideal
zero-to-three-phonon input space. The implemented decoder is assessed
through its computed reference endpoint.

At $\theta=\pi/4$, Eq.~\eqref{sup:sp:ideal-probability} gives
\begin{equation}
 p_\pm^*=\frac5{16}\pm\frac{\sqrt2}{8},\qquad
 \bar p^*=\frac5{16},\qquad \Delta^*=\frac{\sqrt2}{4}.
\end{equation}
For a perfect record of the two equally likely preparations, predicting
$p_\sigma^*$ is optimal. Its Brier gain over a constant is
$2\operatorname{Var}(p_\sigma^*)=1/16$. These design probabilities
motivate the fixed prediction rule used below. The fixed prediction rule evaluated on the complete optical, motional and readout reference gives a gain of approximately $0.0622797$. The
implementation bound is derived from this complete reference.

\section{Statistical task and exact score identities}
\label{sup:sp:statistics}

Let $Z\in\{0,1\}$ be the random preparation label with equal prior
probabilities. Its realization $Z=s$ selects the state with sign
$\sigma=(-1)^s$ in Sec.~\ref{sup:sp:ideal-exchange}. The same control sequence
acts on both preparations, and the prediction rule uses the final
record $M$.
The early operation writes a coherent internal record. Joint readout produces the classical labels $M$ and $Y$, including both memory outcomes.

Write $P_s(m,y)$ for the resulting distribution conditioned on $Z=s$,
and $P=(P_0+P_1)/2$ for its equal-prior mixture. A prediction rule is a
fixed function $q_m\in[0,1]$. Its loss is the two-component Brier loss
$\ell(q_m,y)=2(q_m-y)^2$ \cite{sup:Brier1950,sup:GneitingRaftery2007}.
The best constant under $P$ is
$p=P(Y=1)$, with risk $\mathcal R_{\rm c}(P)=2p(1-p)$. Thus the gain is
\begin{equation}
 G(P;q)=2p(1-p)
       -\sum_{m,y}P(m,y)\,2(q_m-y)^2.
 \label{sup:sp:gain}
\end{equation}
The baseline is optimized under the distribution being tested, while
$q$ remains fixed. This distinction is essential when transferring a
reference score to a perturbed implementation.

\begin{lemma}[Exact score transport]
\label{sup:sp:score-transport}
Let $P$ and $P'$ be two distributions on the same final labels, and
define
\begin{equation}
 f_P(m,y)=2\bigl[(p-y)^2-(q_m-y)^2\bigr],
 \qquad C(P;q)=\max_{m,y}f_P(m,y)-\min_{m,y}f_P(m,y).
\end{equation}
If $\TV(P',P)\le\epsilon$, then
\begin{equation}
 G(P';q)\ge G(P;q)-C(P;q)\epsilon-2\epsilon^2.
 \label{sup:sp:score-bound}
\end{equation}
\end{lemma}
\begin{proof}
Put $p'=P'(Y=1)$. Completing the square gives
\begin{equation}
 \mathbb E_{P'}\,2(p-Y)^2
 =2p'(1-p')+2(p'-p)^2.
\end{equation}
Subtract the record-based risk and use
$G(P;q)=\mathbb E_P f_P$. The exact identity is
\begin{equation}
 G(P';q)=G(P;q)+\sum_{m,y}(P'-P)(m,y)f_P(m,y)
                   -2(p'-p)^2.
 \label{sup:sp:score-identity}
\end{equation}
The signed measure $P'-P$ has zero mass. Its action on a bounded function
is at most that function's range times total variation. Also
$\abs{p'-p}\le\TV(P',P)$, since $Y=1$ is an event. These two
inequalities prove the result, including the quadratic correction for
reoptimizing the constant prediction.
\end{proof}

For separate implementation radii
$\TV(P'_s,P_s)\le\epsilon_s$, mixture convexity gives
\begin{equation}
 \TV\left(\frac{P'_0+P'_1}{2},\frac{P_0+P_1}{2}\right)
 \le\bar\epsilon:=\frac{\epsilon_0+\epsilon_1}{2}.
 \label{sup:sp:unequal-radii}
\end{equation}
Thus the mixture bound uses the average of the two radii. Define the
signed outcome gap $\delta p=P_0(Y=1)-P_1(Y=1)$ and the contrast
$\Delta=|\delta p|$, as in the main text. Event contraction gives
$|\delta p'-\delta p|\le\epsilon_0+\epsilon_1$ and hence
$\Delta'\ge\Delta-\epsilon_0-\epsilon_1$.

The probe-decoder reference gives $P_{\rm ref}$ by summing squared amplitudes over motion and source spin and normalizing for each preparation. The fixed prediction rule uses the two stored approximations to $5/16\pm\sqrt2/8$ described in Sec.~\ref{sup:sec:provenance}. With
$G_{\rm ref}=G(P_{\rm ref};q)$ and $C_{\rm ref}=C(P_{\rm ref};q)$,
the reference calculation gives
\begin{align}
 G_{\rm ref}&\simeq0.0622797,\\
 \Delta_{\rm ref}&\simeq0.352905,\\
 C_{\rm ref}&\simeq0.972272.
\end{align}
Here $\delta p_{\rm ref}>0$, so $\Delta_{\rm ref}=\delta p_{\rm ref}$.
An exact rational comparison identifies the extrema of $f_{P_{\rm ref}}$
as $(m,y)=(0,1)$ and $(1,1)$, so
$C_{\rm ref}=2[(1-q_1)^2-(1-q_0)^2]$. The trace-distance estimates below transfer these reference statistics to the physical model.

\section{Phase-insensitive measurements on independent replicas}
\label{sup:sp:static}

A comparison with a richer information set requires an explicit
statistical experiment. Let $\mathsf X$ be the complete description made
available to a baseline measurement, and assume $\mathsf X$ and the final outcome $Y$
are conditionally independent given $Z$. This applies, for example, to
measurements on independently prepared replicas when, conditional on $Z$, those replicas are independent of the system used for the probe measurement.

\begin{proposition}[Static-description gain]
\label{sup:sp:static-gain}
Let $p_s=P(Y=1\mid Z=s)$, $\Delta=|p_0-p_1|$, and
$d_{\rm info}=\TV(\mathcal L(\mathsf X\mid Z=0),\mathcal L(\mathsf X\mid Z=1))$.
For equal prior probabilities and under the conditional-independence
assumption, the maximum Brier gain from a measurable prediction
$\widehat p(\mathsf X)\in[0,1]$, relative to the best constant, obeys
\begin{equation}
 0\le G_X^*\le \frac{\Delta^2 d_{\rm info}}{2}.
 \label{sup:sp:static-bound}
\end{equation}
\end{proposition}
\begin{proof}
Let $\mu_s$ be the conditional probability law of $\mathsf X$, take the finite
dominating measure $\mu_\Sigma=\mu_0+\mu_1$, and write
$f_s=d\mu_s/d\mu_\Sigma$. The posterior
$r(x)=P(Z=1\mid \mathsf X=x)=f_1/(f_0+f_1)$ is defined on the mixture support.
Conditional independence implies
$\mathbb E(Y\mid\mathsf X)=p_0+(p_1-p_0)r(\mathsf X)$. Squared-loss projection then
gives $G_X^*=2\operatorname{Var}[\mathbb E(Y\mid\mathsf X)]$. Since
$\mathbb E r=1/2$, it follows exactly that
\begin{equation}
 G_X^*=\frac{\Delta^2}{4}
       \int\frac{(f_1-f_0)^2}{f_0+f_1}\,d\mu_\Sigma.
 \label{sup:sp:triangular}
\end{equation}
The integrand is at most $\abs{f_1-f_0}$, whose integral is $2d_{\rm info}$.
This proves the bound, also for mutually singular conditional laws.
\end{proof}

In particular, $d_{\rm info}=0$ makes the optimal $\mathsf X$-based predictor a constant.
Conditional independence separates side information about $Z$ from a
direct record of $Y$: choosing $\mathsf X=Y$ for an outcome independent
of $Z$ gives identical class-conditional laws and perfect prediction.
The bound also depends on the complete joint record. Two binary
coordinates can each be uniform under both labels while their parity
reveals $Z$ exactly. Equation~\eqref{sup:sp:static-bound} therefore applies
to the full information supplied to the baseline measurement.

An exact preparation-time example follows from conjugation symmetry.
Let $\mathcal K$ be complex conjugation
in the fixed Fock basis, whose position wave functions are real. Then
$\ket{\psi_-}=\mathcal K\ket{\psi_+}$. Put
$\rho_\pm=\ket{\psi_\pm}\bra{\psi_\pm}$. For $n$ independently prepared replicas of the same class, let $\mathcal K_n$ be complex conjugation in the product
Fock basis. Consider any complete joint positive operator-valued measure (POVM)
$\mathsf F_{\mathrm{cmp}}$ on those copies satisfying
\begin{equation}
 \mathcal K_n\mathsf F_{\mathrm{cmp}}(B)\mathcal K_n=\mathsf F_{\mathrm{cmp}}(B)
 \quad\hbox{for every measurable outcome set }B.
 \label{sup:sp:real-effects}
\end{equation}
The outcome may be a vector containing the entire calibration record;
Eq.~\eqref{sup:sp:real-effects} is a condition on its joint effects.

\begin{proposition}[Conjugation-invariant copy information]
\label{sup:sp:real-copy}
Under Eq.~\eqref{sup:sp:real-effects}, the two preparations give exactly the
same law of the complete record $\mathsf X$. If the preparation copies are
conditionally independent of the future-task copy given $Z$, every
measurable $\mathsf X$-based prediction in $[0,1]$ has risk at least that of the
best constant for $Y$.
\end{proposition}
\begin{proof}
The two copy states satisfy
$\rho_-^{\otimes n}=\mathcal K_n\rho_+^{\otimes n}\mathcal K_n$. Conjugating the trace and
using Eq.~\eqref{sup:sp:real-effects} shows
$\Tr[\mathsf F_{\mathrm{cmp}}(B)\rho_-^{\otimes n}]=\Tr[\mathsf F_{\mathrm{cmp}}(B)\rho_+^{\otimes n}]$; the latter is
a real probability. Hence $d_{\rm info}=0$. Conditional independence now gives
$P(\mathsf X\in B,Y=y)=P(\mathsf X\in B)P(Y=y)$. More explicitly, every measurable
prediction $\widehat p(\mathsf X)\in[0,1]$
satisfies
\begin{equation}
 \mathbb E\,2(\widehat p(\mathsf X)-Y)^2
 =2p(1-p)+2\mathbb E(\widehat p(\mathsf X)-p)^2.
\end{equation}
Common classical postprocessing preserves the equality of the two laws.
\end{proof}

Position effects, number projectors, and spectral projectors of a real
Hamiltonian are examples of real effects in this basis.
Products of these effects on independent copies remain real. A more
general sequential or adaptive experiment is covered when its complete
effective joint POVM has the same property. The effective effects must
be evaluated at the preparation plane: subsequent evolution or a
phase-sensitive rotation can turn a nominally real final measurement
into complex pulled-back effects. Momentum measurement, for example,
can distinguish the two preparations through phase-sensitive effects.
The information model for a baseline measurement is therefore defined by its
complete effective measurement at the preparation time.

For a different, explicitly calibrated description, specify both the
number of copies and the complete measurement channel.  Let
$\mathsf M_n$ be the common channel that produces the complete baseline
record from $n$ copies, and let $\rho^{(n)}_s$ and
$\widehat\rho^{(n)}_s$ be its actual and reference input states for
$s\in\{0,1\}$.  If
\[
 \Dtr(\rho^{(n)}_s,\widehat\rho^{(n)}_s)
 \le\epsilon_s^{(n)},
\]
measurement contraction and the triangle inequality give
\begin{equation}
 d_{n,\mathrm{actual}}
 \le \min\{1,d_{n,\mathrm{reference}}
                  +\epsilon_0^{(n)}+\epsilon_1^{(n)}\}.
 \label{sup:sp:copy-error-transport}
\end{equation}
Here the errors are for the complete $n$-copy state.  If, instead, the
available bounds $\epsilon_s^{\rm pre}$ are single-copy errors and the
conditional inputs are product states, then
\[
 \Dtr(\rho_s^{\otimes n},\widehat\rho_s^{\otimes n})
 \le n\Dtr(\rho_s,\widehat\rho_s)
 \le n\epsilon_s^{\rm pre},
\]
by telescoping the tensor-product difference.  Consequently,
\begin{equation}
 d_{n,\mathrm{actual}}
 \le\min\{1,d_{n,\mathrm{reference}}
             +n(\epsilon_0^{\rm pre}+\epsilon_1^{\rm pre})\}.
 \label{sup:sp:product-copy-error-transport}
\end{equation}
These distance bounds supplement the conditional-independence and
complete-measurement hypotheses above. Proposition~\ref{sup:sp:real-copy}
establishes equality of the two complete record laws directly for
the preparation-time states, for every $n$.

\section{Density comparison along the normalized dressed-state reference}
\label{sup:sp:density}

We use $\Dtr(\rho,\sigma)=\norm{\rho-\sigma}_1/2$ and Hamiltonians $K$
in Hz, so the coherent generator is $-i2\pi[K,\cdot]$. During the driven
segments, the generator has resolved downward jumps satisfying
\begin{equation}
 \mathcal L_t(\rho)=-i2\pi[K(t),\rho]+\mathcal J(\rho)
                  -\tfrac12\{\Gamma \Pi_{\rm exc},\rho\},
 \quad \mathcal J(\rho)=\sum_\nu L_\nu\rho L_\nu^\dagger,
 \quad \sum_\nu L_\nu^\dagger L_\nu=\Gamma \Pi_{\rm exc}.
 \label{sup:sp:gksl}
\end{equation}
Here $L_\nu=\Pi_{\rm g}L_\nu \Pi_{\rm exc}$, and
$\Gamma=2\pi\times41.3\,\mathrm{MHz}$ is the population-decay rate. The
ground/excited split comprises all 12 and 36 electronic states,
respectively, tensored with the motional and retained auxiliary spaces.
Exact column normalization of the resolved channels imposes the last
identity. It holds for every unitary recoil in an individual resolved jump.

Consider one segment of the encoding, restoration or decoding sequence.  All definitions below
include the coherently retained auxiliary space $\mathscr A$.  Write
\[
 \mathscr G_{18,8}
 =\mathbb C^{12}\otimes\mathbb C^{18}\otimes\mathbb C^8
       \otimes\mathscr A,
 \qquad
 J_P:\mathscr G_{18,8}\longrightarrow\mathscr H_g,
 \qquad J_P^\dagger J_P=I,
\]
where $J_P$ embeds the active levels $0,\ldots,17$ and spectator levels
$0,\ldots,7$ into the full motional Hilbert space.  Thus
\begin{equation}
 P=J_PJ_P^\dagger
   =I_{12}\otimes P_{18}^{(a)}\otimes P_8^{(b)}\otimes I_{\mathscr A}
 \quad\text{on }\mathscr H_g.
 \label{sup:sp:finite-ground-input}
\end{equation}
Let $J_{\rm log}$ be the fixed isometric embedding of the finite logical
reference space into $\mathscr G_{18,8}$.  Its electronic columns are
the logical hyperfine states addressed in that stage.

The differentiable finite vector $\chi(t)$ is the reference curve,
including all coherent columns for one preparation class.  In
particular, it is the finite Fourier--spectral function defined by the
fixed Fourier coefficients and frequencies, with its derivative and
propagation residual evaluated explicitly. The finite maps $\widetilde{\mathcal Q}_1(t)$ and
$\widetilde{\mathcal Q}_2(t)$ take the same logical reference space into
$\mathscr G_{18,8}$. They are the first- and second-order corrections obtained by solving the homological equations for the oscillating Fourier components of the effective ground-state Hamiltonian. In physical motional coordinates they are
\[
 \widetilde{\mathcal Q}_j(t)=\mathsf V_g q_j(t)\mathsf V_{\rm log}^\dagger,
 \qquad j=1,2,
\]
where $q_j(t)$ is a finite Fourier sum with matrix coefficients. The maps $\mathsf V_g$ and $\mathsf V_{\rm log}$ extend the same motional basis matrix to the indicated electronic spaces. The residual includes errors in forming this matrix, eigenvector errors, and its departure from unitarity.

Within each pulse segment the amplitude
$c_{\rm amp}=\alpha|u_{\rm ctrl}|=\nu_{\rm amp}/f_*$ is constant, with
$f_*=1.1\,\mathrm{MHz}$ and $\alpha=0.3/(2\sqrt2)$.  Define
\begin{equation}
 \mathsf G(t)=J_{\rm log}
       +c_{\rm amp}\widetilde{\mathcal Q}_1(t)
       +c_{\rm amp}^{\,2}\widetilde{\mathcal Q}_2(t),
 \qquad \psi(t)=R_g(t)J_P\mathsf G(t)\chi(t).
 \label{sup:sp:defined-ground-curve}
\end{equation}
The internal rotating frame is continuous throughout each optical stage.  In the dimensionless time
$\tau=2\pi f_*(t-t_{\rm stage})$ measured from the stage start time $t_{\rm stage}$, the frame is
\[
 \begin{gathered}
 R_g(\tau)=\operatorname{diag}_i
      e^{-i\varepsilon_i\tau+i p_i\Theta(\tau)}
      \otimes I_{\rm motion}\otimes I_{\mathscr A},\\
 \varepsilon_i=E^{\rm num}_{g,i}/f_*,\qquad
 p_i=1_{\{F_i=2\}},\qquad
 \Theta(\tau)=\Theta_0+\int_0^\tau\kappa_{\rm sb}(v)\,dv.
 \end{gathered}
\]
Here $\kappa_{\rm sb}=0,1$ selects the carrier or red-sideband convention, and
the initial phase is the same one used by the physical-matching
comparison. The frame acts internally, so $[R_g,P]=0$ and
$P\psi(t)=\psi(t)$. The physical residual includes the full output
space. The certified lower bound on $\|\psi(t)\|$ is positive throughout each
segment. Thus $u(t)=\psi(t)/\|\psi(t)\|$ also belongs to
$\operatorname{Ran}P$.

All coherent columns belonging to a preparation class are normalized
together.  Equivalently, a column matrix is vectorized in the retained
auxiliary space and its Frobenius norm is the vector norm.

The complex-denominator dressing map $F_c$ assigns an excited-state amplitude $F_c\psi$ to the ground amplitude $\psi$ (Sec.~\ref{sup:sp:complex}). The pair lies on the graph of this operator. Its normalized vector $v_c$ and density operator $\rho_c$ are
\begin{equation}
 z_c=\binom{\psi}{F_c\psi},\qquad
 v_c=z_c/\norm{z_c},\qquad \rho_c=\ket{v_c}\bra{v_c},
 \qquad \gamma=\Gamma/(4\pi).
\end{equation}

\begin{lemma}[Residual of the normalized dressed state]
\label{sup:sp:graph-residual}
Set $\mathcal D_t=i\partial_t/(2\pi)$,
$e_c=(K-i\gamma \Pi_{\rm exc}-\mathcal D_t)v_c$, and
$h_c=(I-\ket{v_c}\bra{v_c})e_c$. Then, with
$p_e=\bra{v_c}\Pi_{\rm exc}\ket{v_c}$,
\begin{align}
 \mathcal L_t(\rho_c)-\dot\rho_c
 &=-i2\pi(h_cv_c^\dagger-v_ch_c^\dagger)
       +\mathcal J(\rho_c)-\Gamma p_e\rho_c,\label{sup:sp:density-identity}\\
 \tfrac12\norm{\mathcal L_t(\rho_c)-\dot\rho_c}_1
 &\le2\pi\norm{h_c}+\Gamma p_e.\label{sup:sp:density-bound}
\end{align}
\end{lemma}
\begin{proof}
Put $\alpha_c=\langle v_c,e_c\rangle$ and
$h_c=e_c-\alpha_c v_c$.  Since $\|v_c\|=1$,
$\langle v_c,\dot v_c\rangle$ is purely imaginary.  Hermiticity of
$K$ and the definition $\gamma=\Gamma/(4\pi)$ imply
\[
 \operatorname{Im}\alpha_c=-\gamma p_e.
\]
Direct differentiation, with the Hz convention kept explicitly, gives
\[
 \mathcal L_t(\rho_c)-\dot\rho_c
   =-i2\pi(e_cv_c^\dagger-v_ce_c^\dagger)+\mathcal J(\rho_c).
\]
The parallel part of the first term is
$4\pi\operatorname{Im}\alpha_c\,\rho_c=-\Gamma p_e\rho_c$.
This proves the density identity from the uncentered physical residual.
Because $h_c\perp v_c$, the Hermitian operator
$-i2\pi(h_cv_c^\dagger-v_ch_c^\dagger)$ has its two nonzero eigenvalues
equal to $\pm2\pi\|h_c\|$.  Its half trace norm is therefore exactly
$2\pi\|h_c\|$.  Finally, $\mathcal J(\rho_c)$ and
$\Gamma p_e\rho_c$ are positive with the same trace $\Gamma p_e$,
so their difference has half trace norm at most $\Gamma p_e$.
\end{proof}

For any differentiable reference density curve, variation of constants
and completely positive and trace-preserving (CPTP) trace-norm contraction
bound its endpoint error by its initial
error plus the integral of the half trace norm of its density residual
\cite{sup:Etienney2026}.
For a piecewise reference curve, add the trace distance between the references on either side of each junction. Continuous residuals
and junction comparisons use the same full generator, including its
dissipative terms.

\section{Complex denominators and controlled scalar removal}
\label{sup:sp:complex}

Write the electronic block Hamiltonian as
$K=\left(\begin{smallmatrix}K_g&B^\dagger\\B&K_e\end{smallmatrix}\right)$.
The dressing map with real denominators is $F=T_1+T_m+T_{3g}$, with Riccati residual
\begin{equation}
 R=B+K_eF-\mathcal D_tF-F(K_g+B^\dagger F).
\end{equation}
For an optical component with detuning
$d=f_a+G_g-X_e$ and numerator $b$, define
\begin{equation}
 T_{1c}=\frac{b}{d+i\gamma},\qquad
 \delta=T_{1c}-T_1=\frac{-i\gamma b}{d(d+i\gamma)},\qquad F_c=F+\delta.
 \label{sup:sp:complex-denominator}
\end{equation}
The closed-form expression on the right is used to enclose the small
difference. For differentiable ground-to-excited
amplitude maps $X(t):\mathscr H_g\to\mathscr H_e$, define
\[
 \mathcal H_{\rm at}X
 =\mathcal D_tX+XK_{g,\rm at}-K_{e,\rm at}X.
\]
Here $K_{g,\rm at}=G$ and
$K_{e,\rm at}=E=\operatorname{diag}(X_e-f_0)$ are the
atomic blocks in the pump-rotating frame of
Eq.~\eqref{sup:eq:si-full-optical-H}, extended by identities on
motion and retained registers. These blocks contain the internal
atomic energies; $\mathcal H_{\rm at}$ acts on amplitude maps.
Within a single pulse segment, an optical component has time dependence
$e^{-i\phi_a(t)}$, with $\dot\phi_a=2\pi(f_a-f_0)$.
Its $(e,g)$ coefficient is therefore multiplied by
\[
 (f_a-f_0)+G_g-(X_e-f_0)=f_a+G_g-X_e=d.
\]
Consequently $\mathcal H_{\rm at}\delta=-i\gamma T_{1c}$, and the
atomic part of the Riccati residual is $-\mathcal H_{\rm at}F$.
With ground compensation $C_g$ and zero excited compensation,
direct expansion therefore gives
\begin{equation}
 \begin{split}
 R_c-R={}&[K_m,\delta]-\delta C_g-i\gamma(T_m+T_{3g})\\
 &-FB^\dagger\delta-\delta B^\dagger F-\delta B^\dagger\delta.
 \end{split}
 \label{sup:sp:riccati-difference}
\end{equation}
The leading decay contribution to $T_1$ cancels algebraically; all six
remaining terms are retained. The common scalar position potential
commutes with $\delta$. Its force contribution involving $T_m$ already
belongs to the original physical residual $R$ and remains there.

The extra ground-block action is $D_\delta=B^\dagger\delta$.
For any complex scalar $\mu(t)$ and any ground residual $a$, the vectors
\begin{equation}
 \binom{a-\mu\psi}{R_c\psi+F_c(a-\mu\psi)}
 \quad\hbox{and}\quad
 \binom{a}{R_c\psi+F_ca}
\end{equation}
differ by $-\mu z_c$, so their projections perpendicular to $v_c$ agree.
This projection preserves the reference curve. The uncentered
physical residual supplies both the trace balance in
Lemma~\ref{sup:sp:graph-residual} and the decay and Riccati terms.

To retain the actual optical geometry, write
\begin{equation}
 D_\delta=\nu_{\rm amp}\sum_\xi e^{-i\theta_\xi(t)}M_\xi U_{\eta_\xi},
 \qquad U_\eta=e^{i\eta Q_a},\quad Q_a=a+a^\dagger,
\end{equation}
and choose fixed scalar coefficients $\mu_\xi$, with
$\mu(t)=\nu_{\rm amp}\sum_\xi\mu_\xi e^{-i\theta_\xi(t)}$. Exactly,
\begin{equation}
 D_\delta-\mu I=\nu_{\rm amp}\sum_\xi e^{-i\theta_\xi(t)}
 \bigl[(M_\xi-\mu_\xi I)U_{\eta_\xi}
       +\mu_\xi(U_{\eta_\xi}-I)\bigr].
 \label{sup:sp:spatial-remainder}
\end{equation}
On the finite input projector $P$, the second term contributes at most
$\nu_{\rm amp}\sum_\xi\abs{\mu_\xi}\abs{\eta_\xi}\norm{Q_aP}$.

For $J_a=i(a^\dagger-a)$, the exact relation
$J_aU_\eta=U_\eta(J_a+2\eta)$ yields
\begin{equation}
 J_a(U_\eta-I)P=(U_\eta-I)J_aP+2\eta U_\eta P.
\end{equation}
Writing $T_m=\sqrt{\nu_{\rm amp}}\sum_a U_{\eta_a}(C_{0a}+C_{1a}J_a)$, and setting
$b_j\ge\sum_a\norm{C_{ja}}$, gives
\begin{equation}
 \norm{T_m(U_\eta-I)P}
 \le\sqrt{\nu_{\rm amp}}\abs{\eta}
       [b_0\norm{Q_aP}+b_1(\norm{Q_aJ_aP}+2)].
 \label{sup:sp:momentum-spatial}
\end{equation}
For 18 active input levels one may use
$\norm{Q_aJ_aP}\le4\sqrt{18\cdot19}$. Degree-one momentum expressions
retain all 19 output rows before factoring the final infinite-dimensional
unitary displacement. In each segment the same scalar enters
the unweighted and $T_m$-weighted actions. The displayed compositions
include the complete residual-vector output.

To bound the residual $h_c$ orthogonal to the normalized dressed state $v_c$, we separate the ground and excited components.  Set $\operatorname{sym}X=(X+X^\dagger)/2$ and
$\operatorname{anti}X=(X-X^\dagger)/2$.  With the same corrected curve
$\psi$, define
\begin{align}
 a_H&=\bigl(K_g+\operatorname{sym}(B^\dagger T_1)\bigr)\psi
             -\mathcal D_t\psi-\sigma_H(t)\psi,\nonumber\\
 \mathcal Q_g&=\operatorname{anti}(B^\dagger T_1)
                    +B^\dagger(T_m+T_{3g}),\nonumber\\
 \widehat D_\delta&=B^\dagger\delta-\mu(t)I,
 \qquad a_*=a_H+\mathcal Q_g\psi+\widehat D_\delta\psi.
 \label{sup:sp:horizontal-components}
\end{align}
The real scalar $\sigma_H$ is the already matched scalar optical phase;
$\mu$ is the chosen complex scalar from the preceding spatial
decomposition. Projection perpendicular to $v_c$ removes their common component along the physical reference vector. In particular,
\[
 (K_g+B^\dagger F_c)\psi-\mathcal D_t\psi
       =a_*+(\sigma_H+\mu)\psi.
\]
Let
\[
 F_{b,c}=T_1+T_{3g}+\delta,\qquad
 \Delta R=R_c-R,\qquad N_c=\|z_c\|.
\]
The product rule for $z_c=(\psi,F_c\psi)$, followed by projection
orthogonal to $v_c$, yields the exact identity
\begin{equation}
 h_c=\frac{I-v_cv_c^\dagger}{N_c}
 \left\{
       \binom{a_*}{F_{b,c}a_*}
       +\binom{0}{R\psi+\Delta R\psi+T_ma_*}
 \right\}.
 \label{sup:sp:horizontal-decomposition}
\end{equation}
The derivative of $N_c$ and the scalar
$(\sigma_H+\mu)z_c$ are parallel to $v_c$ and hence vanish under this
projection.

For a vector-valued function $w(t)$ on pulse segment
$I_k=[t_k,t_{k+1}]$, write
\[
 \mathscr I_k[w]
   =2\pi\int_{I_k}\frac{\|w(t)\|}{\|\psi(t)\|}\,dt.
\]
Choose eight nonnegative upper bounds satisfying
\begin{alignat}{2}
 A_{H,k}&\ge\mathscr I_k[a_H],&\qquad
 M_{H,k}&\ge\mathscr I_k[T_ma_H],\nonumber\\
 I_{Q,k}&\ge\mathscr I_k[\mathcal Q_g\psi],&
 I_{T_mQ,k}&\ge\mathscr I_k[T_m\mathcal Q_g\psi],\nonumber\\
 I_{D,k}&\ge\mathscr I_k[\widehat D_\delta\psi],&
 I_{T_mD,k}&\ge\mathscr I_k[T_m\widehat D_\delta\psi],\nonumber\\
 I_{R,k}&\ge\mathscr I_k[R\psi],&
 I_{\delta R,k}&\ge\mathscr I_k[\Delta R\psi].
 \label{sup:sp:horizontal-action-definitions}
\end{alignat}
All are defined for the same preparation class, whose index is
suppressed.  Define also
\[
 \mathcal H_k=2\pi\int_{I_k}\|h_c(t)\|\,dt,
 \qquad
 \beta_{c,k}\ge\sup_{t\in I_k}\|F_{b,c}(t)\|.
\]
Using $N_c\ge\|\psi\|$ in
Eq.~\eqref{sup:sp:horizontal-decomposition}, the triangle inequality and
$\|(x,F_{b,c}x)\|\le\sqrt{1+\beta_{c,k}^2}\|x\|$ give
\begin{equation}
 \begin{split}
 \mathcal H_k\le{}&\sqrt{1+\beta_{c,k}^2}
       (A_{H,k}+I_{Q,k}+I_{D,k})+I_{R,k}+I_{\delta R,k}\\
       &+M_{H,k}+I_{T_mQ,k}+I_{T_mD,k}.
 \end{split}
 \label{sup:sp:horizontal-ledger}
\end{equation}
Thus $I_Q$ denotes a ground-residual correction and
$\mathcal H_k$ the integrated norm of the orthogonal residual.  Only $F_{b,c}$ is assigned a global operator norm.
The three $T_m$ terms bound the displayed compositions with
unrestricted output.

A uniform lower bound
$n_{\psi,k}\le\inf_{I_k}\|\psi(t)\|$ turns a certified squared-action
integral into a valid action bound through
\[
 \mathscr I_k[w]
 \le\frac{2\pi\sqrt{t_{k+1}-t_k}}{n_{\psi,k}}
            \left(\int_{I_k}\|w(t)\|^2dt\right)^{1/2}.
\]
When a uniform input bound $\|XP\|\le x_k$ is used instead,
$P\psi=\psi$ directly gives
$\mathscr I_k[X\psi]\le2\pi(t_{k+1}-t_k)x_k$.
The ordinary and momentum-weighted centered terms share the same
$\mu(t)$.

\section{Population integration with retained spatial differences}
\label{sup:sp:population}

The radiative jump contribution in Eq.~\eqref{sup:sp:density-bound} is evaluated
for the same $F_c$ and the same normalized ground direction
$u=\psi/\norm{\psi}$. Write
$T_{1c}=\sqrt{\nu_{\rm amp}}\sum_a C_a\otimes U_a$, and for each pair decompose
$C_a^\dagger C_b=\mu_{ab}I_{12}+N_{ab}$ over all 12 ground states.
The diagonal terms sum to $D_0=\sum_a C_a^\dagger C_a$. The scalar part
has expectation
\begin{equation}
 \langle u,\mu_{ab}U_{\eta_b-\eta_a}u\rangle
 =\mu_{ab}+\mu_{ab}\langle u,(U_{\eta_b-\eta_a}-I)u\rangle.
\end{equation}
The first term is independent of the moving state. Its optical beat can
therefore be integrated exactly over a pulse segment, giving
\begin{equation}
 I_{ab}=\abs{\int_0^T e^{i2\pi\Delta f_{ab}t}\,dt}
 =\frac{\abs{\sin(\pi\Delta f_{ab}T)}}{\pi\abs{\Delta f_{ab}}},
\end{equation}
with $I_{ab}=T$ at zero frequency difference. The remaining displacement
has norm at most
$\min\{2,\abs{\eta_b-\eta_a}\norm{Q_aP}\}$ on $P$. Consequently,
\begin{equation}
 \begin{split}
 \int_0^T\norm{T_{1c}u}^2dt\le\nu_{\rm amp}\biggl[&T\norm{D_0}
 +2\sum_{a<b}\bigl(\abs{\mu_{ab}}I_{ab}+T\norm{N_{ab}}\\
 &+T\abs{\mu_{ab}}\min\{2,\abs{\eta_b-\eta_a}\norm{Q_aP}\}\bigr)\biggr].
 \end{split}
 \label{sup:sp:population-integral}
\end{equation}
If $m\ge\norm{T_mP}+\norm{T_{3g}}$ and $t_1\ge\norm{T_{1c}}$, then
\begin{equation}
 p_e=\frac{\norm{F_cu}^2}{1+\norm{F_cu}^2}
 \le\norm{T_{1c}u}^2+2t_1m+m^2.
\end{equation}
Thus adding $T(2t_1m+m^2)$ to
Eq.~\eqref{sup:sp:population-integral} and multiplying by $\Gamma$ gives a
bound on the radiative jump contribution. An independent uniform population
bound uses certified logical-column norms, the full-space ground
correction and the uniform lower bound on the reference norm. Summing the smaller of the two bounds on each segment gives at most $0.00856535$ across encoding, restoration and decoding. This term includes the recoil from every resolved radiative jump.

\section{Driven-boundary contraction over an existing short window}
\label{sup:sp:boundary}

At a pulse switch the dressing map changes, giving a low-rank difference between the two reference densities. For each switch treated by the short-window estimate we bound that difference after the first $T=100\,\mathrm{ns}$ of the next segment. The encoding and restoration stages end with direct endpoint estimates. At the end of decoding the first $10\,\mu\mathrm{s}$ of final readout provide the decay window under the probe conditions in Sec.~\ref{sup:sec:si-terminal-readout}.

The bounded first-order dressing map $T_1$ defines
\begin{equation}
 S_1=\begin{pmatrix}0&-T_1^\dagger\\T_1&0\end{pmatrix},
 \qquad W=e^{S_1},\qquad \sigma_W\ge\norm{S_1}.
\end{equation}
For the atomic Hamiltonian and optical off-diagonal coupling $V$, the
exact identity $V+[K_{\rm at},S_1]-\mathcal D_tS_1=0$ gives
\begin{equation}
 W^\dagger(K_{\rm at}+V)W-W^\dagger\mathcal D_tW
 =K_{\rm at}+\sum_{n\ge1}\frac{n}{(n+1)!}
                         \operatorname{ad}_{S_1}^n V,
 \quad \operatorname{ad}_{S_1}X=[X,S_1].
\end{equation}
This cancellation is performed before taking norms. The diagonal
electronic blocks of the transformed atomic, optical and compensation
terms are retained in a comparison Hamiltonian $K_0$, together with the
undressed motional Hamiltonian. The entire kinetic remainder $R_m$
defined below is kept in the generator difference.
Within a pulse segment write the individual optical terms as
\[
 B(t,Q_a)=\sum_{a\in\mathcal B}B_a e^{-i\theta_a(t)}e^{i\eta_aQ_a},
 \qquad
 T_1(t,Q_a)=\sum_{a\in\mathcal B}T_a e^{-i\theta_a(t)}e^{i\eta_aQ_a}.
\]
The matrices $B_a,T_a$ include the amplitude of the segment. The matrix $T_a$ uses
the entrywise real atomic denominator for that component.  The bounds
used below are the componentwise triangle bounds
\begin{equation}
 \sigma_W\ge\sum_a\|T_a\|,\qquad
 b\ge\sum_a\|B_a\|,\qquad
 \eta\ge\max_a|\eta_a|.
 \label{sup:sp:componentwise-optical-caps}
\end{equation}
These sums include the interval-enclosed matrix-formation errors. With
$V=\left(\begin{smallmatrix}0&B^\dagger\\B&0\end{smallmatrix}\right)$,
the off-diagonal block structure gives
\[
 \|\partial_{Q_a} S_1\|\le\eta\sigma_W,\qquad
 \|\partial_{Q_a}^2S_1\|\le\eta^2\sigma_W,\qquad
 \|V\|\le b,\qquad \|\partial_{Q_a}V\|\le\eta b.
\]
Here $C=\operatorname{diag}(C_g,0_e)$ is the position-independent
electronic compensation. Its norm in hertz has upper bound $c\ge\|C\|$.
The remaining off-diagonal block has norm bounded by
\begin{align}
 r&=r_V+r_C,\qquad
 r_V\le b\sum_{m\ge1}\frac{2m(2\sigma_W)^{2m}}{(2m+1)!},
 \qquad r_C\le c\sinh(2\sigma_W).
\end{align}
The nonnegative series and its explicit tail are enclosed in the
boundary certificate.  Denote the retained optical diagonal correction
by $\Omega$.

The derivative of an $n$-fold nested commutator has $n+1$ terms for
$\operatorname{ad}_{S_1}^{n}V$, each bounded using
Eq.~\eqref{sup:sp:componentwise-optical-caps}.  Consequently,
\[
 \|\partial_{Q_a}\operatorname{ad}_{S_1}^{n}V\|
       \le(n+1)\eta b(2\sigma_W)^n,
 \qquad
 \|\partial_{Q_a}\operatorname{ad}_{S_1}^{n}C\|
       \le n\eta c(2\sigma_W)^n.
\]
Summing the odd $V$ terms with coefficient $n/(n+1)!$ and the even
$C$ terms with coefficient $1/n!$ proves
\[
 \|\partial_{Q_a}\Omega\|
 \le 2\eta b\sigma_W\cosh(2\sigma_W)+2\eta \sigma_W c\sinh(2\sigma_W)=F_Q.
\]
These estimates retain the matrix order in every nested commutator.

Here $Q_a=a+a^\dagger$ and $J_a=i(a^\dagger-a)$ are the active
motional quadratures.
The scalar motional potential commutes with $W(Q_a)$. Let
$s_1=\eta\sigma_W$, $s_2=\eta^2\sigma_W$, and
$A_Q=-2iW^\dagger\partial_{Q_a}W$. Differentiating the unitary exponential
gives $\norm{A_Q}\le2s_1$ and
$\norm{A'_Q}\le2s_2+4s_1^2$. Hence the kinetic remainder satisfies
\begin{equation}
 R_m=\frac f4[(J_a+A_Q)^2-J_a^2],\qquad
 \norm{R_mv}\le fs_1\norm{J_av}+f(s_2+3s_1^2)\norm v.
 \label{sup:sp:kinetic-bound}
\end{equation}
The spectator momentum commutes with this dressing.

During optical driving, $K_m=H_m/h$ denotes the physical
motional Hamiltonian of Eq.~\eqref{sup:eq:si-motion-H}, including its
harmonic zero-point energy. The active coordinate has frequency $f$;
the spectator frequency is $f_{\rm sp}=rf=1.21\,\mathrm{MHz}$.
The source is active in $\mathsf{E},\mathsf{A}$ and the probe is active in $\mathsf{D}$.
Put
\[
 Q_a=a+a^\dagger,\quad J_a=i(a^\dagger-a),\qquad
 Q_b=b+b^\dagger,\quad J_b=i(b^\dagger-b),
 \quad f_a=f,\quad f_b=f_{\rm sp}.
\]
Let $V_{\rm sm}$ be the positive, unsubtracted softened Coulomb
potential and let
$V_0=C_{\rm C}/(hd_{\mathrm{eq}})$.  Its signed linear coefficients and local
quadratic counterterms satisfy
$|\ell_j|=V_0x_{0j}/d_{\mathrm{eq}}$ and
$\kappa_{{\rm C},j}=V_0(x_{0j}/d_{\mathrm{eq}})^2$.  Thus
\[
 K_m=\sum_{j=a,b}\frac{f_j}{4}(J_j^2+Q_j^2)
       +\frac{V_{\rm sm}}{h}-V_0
       +\sum_{j=a,b}(\ell_jQ_j-\kappa_{{\rm C},j}Q_j^2).
\]
With $a_j=f_j/4-\kappa_{{\rm C},j}>0$ define the physical offset
\begin{equation}
 C_+=V_0+\sum_{j=a,b}\frac{\ell_j^2}{4a_j}.
 \label{sup:sp:physical-positive-offset}
\end{equation}
Completing the square now gives the exact equality
\begin{equation}
 K_+=K_m+C_+
 =\frac f4J_a^2+\frac{f_{\rm sp}}4J_b^2
   +\sum_{j=a,b}a_j\left(Q_j+\frac{\ell_j}{2a_j}\right)^2
   +\frac{V_{\rm sm}}{h}
 \ge\frac f4J_a^2.
 \label{sup:sp:positive-energy}
\end{equation}
Equivalently, the normal-ordered convention
$K_m^{(0)}=K_m-(f+f_{\rm sp})I/2$ uses
$C_0=C_++(f+f_{\rm sp})/2$, and
$K_m^{(0)}+C_0=K_+$.  The stored energy calculation uses this latter
convention.  Both conventions define the same positive operator and
the same energy bound.

The finite-input estimate can be made explicit.  Let
$\widetilde{\xi}=\xi/d_{\mathrm{eq}}$ and
$\lambda_{\rm rot}=\sqrt{x_{0a}^2+x_{0b}^2}/d_{\mathrm{eq}}$.  After a mode rotation,
$\widetilde{\xi}=\lambda_{\rm rot}(\widetilde a+\widetilde a^\dagger)$; the total oscillator number is invariant
under this rotation.  Since $P_{18}^{(a)}P_8^{(b)}$ has total number
at most $24$, successive applications of the ladder operators give
\begin{equation}
 \|\widetilde{\xi}^mP\|\le M_m,
 \qquad
 M_m=\lambda_{\rm rot}^m\prod_{j=1}^{m}
                   (\sqrt{24+j-1}+\sqrt{24+j}).
 \label{sup:sp:finite-input-coordinate-moments}
\end{equation}
This bounds a vector norm of $\widetilde{\xi}^m$, so its square bounds the
corresponding probability tail.  For $r_*=1/10$ and normalized
$u\in\operatorname{Ran}P$,
\[
 \|1_{\{|\widetilde{\xi}|>r_*\}}u\|\le M_{20}/r_*^{20}.
\]
On $|\widetilde{\xi}|\le r_*$ the positive potential in Hz is at most
$V_0/(1-r_*)$, and everywhere it is at most
$V_{\max}=C_{\rm C}/(h\sqrt\pi\ell_{\rm sm})$.  Hence
\begin{equation}
 \left\langle u,\frac{V_{\rm sm}}{h}u\right\rangle
 \le U_{{\rm sm},P}:=
       \frac{V_0}{1-r_*}
        +V_{\max}\left(\frac{M_{20}}{r_*^{20}}\right)^2.
 \label{sup:sp:positive-potential-input-cap}
\end{equation}
Dropping only the negative terms $-\kappa_{{\rm C},j}Q_j^2$ and using
$\|Q_aP\|\le2\sqrt{18}$, $\|Q_bP\|\le2\sqrt8$ yields
\begin{equation}
 \begin{split}
 \langle u,K_+u\rangle\le{}&
 C_++\frac{35}{2}f+\frac{15}{2}f_{\rm sp}+U_{{\rm sm},P}-V_0\\
 &+2|\ell_a|\sqrt{18}+2|\ell_b|\sqrt8
 \le E_u.
 \end{split}
 \label{sup:sp:positive-energy-input-cap}
\end{equation}
These estimates give $E_u<5.55548\times10^9\,\mathrm{Hz}$ after upward rounding. In the normal-ordered convention, the same bound follows from
$C_0+17f+7f_{\rm sp}+U_{{\rm sm},P}-V_0
 +2|\ell_a|\sqrt{18}+2|\ell_b|\sqrt8$.
This argument bounds the full positive potential.

Displacements obey
$\norm{K_+^{1/2}U_\eta u}\le\norm{K_+^{1/2}u}+\sqrt f\abs\eta\norm u$.
For the block-diagonal reference propagation, only $\Omega$ changes this
energy. Equation~\eqref{sup:sp:positive-energy} and its commutator imply
\begin{equation}
 \frac{d}{dt}\sqrt{\langle v,K_+v\rangle}
 \le2\pi\sqrt f F_Q\norm v.
 \label{sup:sp:energy-growth}
\end{equation}
Consequently the estimate requires only short-window energy growth
on the reference vectors.

Consider $X_{\rm ge}=\ket u\bra w+\ket w\bra u$, where $u=\Pi_{\rm g}u$, $w=\Pi_{\rm exc}w$,
$\norm u=1$, and $\norm w=d$. Assume
$u,w\in\operatorname{Dom}(K_+^{1/2})$ and
$\norm{K_+^{1/2}u}\le\sqrt{E_u}$. In the present application
$u\in\operatorname{Ran}P$, so Eq.~\eqref{sup:sp:positive-energy-input-cap}
supplies this bound. The reference generator uses $K_0$ and the original
downward jumps. Its cross block is exactly
\begin{equation}
 \Psi_t(X_{\rm ge})=e^{-\Gamma t/2}
       (\ket{u_t}\bra{w_t}+\ket{w_t}\bra{u_t}),
\end{equation}
with unitary propagation inside the two electronic blocks. In the
dressed true generator the jump column changes by at most
$2\sigma_W\sqrt\Gamma$, and its loss operator changes by at most $2\Gamma\sigma_W$.
In the jump term, changing the column on either side contributes at most $(2\sigma_W\sqrt{\Gamma})\sqrt{\Gamma}$ in induced trace norm. The two changes together contribute $4\Gamma\sigma_W$. The anticommutator has a factor of $1/2$ and two products with the change in the loss operator, giving a further $2\Gamma\sigma_W$. The dissipator difference is thus bounded by $6\Gamma\sigma_W$.

Set $\lambda_c=\Gamma/2$, $I_0=(1-e^{-\lambda_cT})/\lambda_c$, and
$I_1=[1-e^{-\lambda_cT}(1+\lambda_cT)]/\lambda_c^2$. If
$e_w\ge\norm{K_+^{1/2}w}$, Duhamel's formula gives
\begin{equation}
 \begin{split}
 \tfrac12\norm{\Phi_T(X_{\rm ge})}_1\le{}&
 d[e^{-\lambda_cT}+2\sigma_W+6\Gamma\sigma_W I_0+4\pi rI_0
                    +4\pi f(s_2+3s_1^2)I_0]\\
 &+4\pi\sqrt f\,s_1(\sqrt{E_u}d+e_w)I_0
   +16\pi^2fs_1F_QdI_1.
 \end{split}
 \label{sup:sp:short-window}
\end{equation}
In the notation of the main text, the two action bounds are
\[
 \begin{aligned}
 \mathcal A={}&6\Gamma\sigma_W d+4\pi rd+4\pi f(s_2+3s_1^2)d
       +4\pi\sqrt f\,s_1(\sqrt{E_u}d+e_w),\\
 \mathcal B={}&16\pi^2fs_1F_Qd.
 \end{aligned}
\]
They bound the generator difference on the blockwise unitary $X_{\rm ge}(t)$,
before multiplication by $e^{-\lambda_ct}$. 
Indeed, the initial change of frame costs at most $2\sigma_W d$ in half trace
norm. The bounded Hamiltonian remainder contributes $4\pi rdI_0$.
For the unbounded remainder use
$\norm{[R_m,X_{\rm ge}]}_1/2\le\norm{R_mu}d+\norm{R_mw}$, followed by
Eqs.~\eqref{sup:sp:kinetic-bound}--\eqref{sup:sp:energy-growth}. The jump
perturbation integrates to $6\Gamma\sigma_W dI_0\le12\sigma_W d$. The outer propagator in the Duhamel integral acts contractively in trace norm.

\paragraph{Domains and extension of the integral identity.}
Work on the finite electronic space tensored with $L^2(\mathbb R^2)$.
The positive coefficients $a_j$ and the strictly positive softening
length give a confining quadratic Hamiltonian plus linear terms and
a bounded smooth potential. The finite-electronic Schwartz space
is a common core for the corresponding oscillator Hamiltonians, whose
domain is that of
$-\partial_{Q_a}^2-\partial_{Q_b}^2+Q_a^2+Q_b^2$.
Within each pulse segment, the optical coefficients are
finite sums of smooth bounded plane-wave multipliers. The first
two spatial derivatives of $W$ are bounded as above; multiplication
by $W$ therefore preserves the Hamiltonian domain and the energy
form domain $\operatorname{Dom}(K_+^{1/2})$, equivalently
$H^1(\mathbb R^2)\cap\{v:|\mathbf Q|v\in L^2\}$ on each electronic
component, where $\mathbf Q=(Q_a,Q_b)$.
The retained optical correction is bounded, with bounded first and
second spatial derivatives. Its
time dependence is smooth within each segment. The junction estimates account for changes at its endpoints.

The internal decay operators and the unitary recoil multipliers
define a bounded dissipative perturbation on trace-class
operators, with total rate $\Gamma$. Together with the
Hamiltonian propagator this gives the CPTP evolution used here.
The plane-wave recoil multipliers also preserve the oscillator
domain. The integral identity holds for finite-rank cross operators built from vectors in the common core.
Equations~\eqref{sup:sp:kinetic-bound}--\eqref{sup:sp:energy-growth}
bound the generator difference on the reference vectors by the
integrable function $e^{-\lambda_ct}(\mathcal A+\mathcal Bt)$.
Approximating $u,w$ in the $K_+$ form norm extends the identity
and its bound to the finite-energy vectors stated above, using
trace-norm continuity and contractivity of the outer propagator. The energy estimates act on the reference vectors inside the integral.

At a switch of the dressing map, compare each normalized
$(u,F_iu)$ with $(u,T_{1,i}u)$. This contributes at most
$m_i=\norm{T_{m,i}P}+\norm{T_{3g,i}P}$. Put $x_i=T_{1,i}u$. The
diagonal part of the remaining density difference has half trace norm
at most $2\max_i\norm{x_i}\norm{x_+-x_-}$; a bare endpoint can use its
exact population bound. The cross part has the preceding form with
\begin{equation}
 w=\frac{x_+}{1+\norm{x_+}^2}-\frac{x_-}{1+\norm{x_-}^2}.
\end{equation}
The map $x\mapsto x/(1+\norm x^2)$ is 1-Lipschitz in the underlying
real Hilbert norm, giving $d\le\norm{x_+-x_-}$. Its energy is bounded by
the sum of the energies of the two displaced first-order reference vectors. Each complete
admissible comparison path is evaluated, and the smaller complete
path bound is selected.

At each endpoint, the difference between the complex- and real-denominator dressing maps contributes at most $\norm\delta$ once. For normalized dressed vectors this follows from
$\Dtr(v_xv_x^\dagger,v_yv_y^\dagger)\le\norm{x-y}$.
For any later common CPTP map and any final joint POVM, contraction
preserves the half-trace-norm bound on the Hermitian, zero-trace
difference. The improvement therefore controls the whole joint
distribution.

\section{Composition and numerical result}
\label{sup:sp:composition}

Equation~\eqref{sup:sp:gksl} governs the continuous optical residual, radiative jumps and pulse switches. At each change of the active ion we relabel the oscillator coordinates in the reference tensor. Between encoding and restoration we compare the endpoints after the $10\,\mu\mathrm{s}$ of motion concurrent with the coherent RF copy. The optical boundary estimates include the connections to the spectral endpoints, and the RF-copy error enters separately. At the end of restoration, a common finite Hamiltonian connects the optical reference to the subsequent motional evolution. The source spin, memory and motion retain their relative phases throughout.

The readout count and RF bound acts on the matched bare logical
reference after the $\mathsf{D}$ boundary comparison. Its resolved-transition
model has the fixed rates, gating, and monomial RF operations. Under
the associated recoil assumptions, the adjoint diagonal-effect algebra
remains of the form $D_{\rm int}\otimes I_{\rm motion}$, since a resolved
jump $\sqrt{R_{ij}}\ket i\bra j\otimes U_{ij}$ maps such an effect to
$R_{ij}d_i\ket j\bra j\otimes I$. This permits motional entanglement and
unitary recoil while retaining the logical counting bound.

Using the component upper bounds generated by the accompanying
verification algorithms, the composition gives two stages of comparison:
\begin{align}
 \epsilon^{\rm pre}_0&\le0.0272483,&
 \epsilon^{\rm pre}_1&\le0.0296894,\\
 \epsilon^{\rm out}_0&\le0.0344018,&
 \epsilon^{\rm out}_1&\le0.0367419.
\end{align}
The pre-exchange bounds compare each model state $\rho_s^{\rm pre}$ with its normalized control reference at the start of resonant exchange. To quantify restoration directly, consider the projector
\[
 \Pi_s^{\rm mot}=
    \ket{\psi_s}\bra{\psi_s}_S\otimes\ket 0\bra 0_P\otimes I_{\rm int}
\]
in the matched oscillator basis. It tests whether the two oscillators occupy the input source state and the probe vacuum, summing over all internal states. At this time the reference amplitudes are $v_{n_S,n_P,q,s,m}$, where $q$ labels the source control spin and $m$ its memory. For class $s$, put $N_s^2=\sum_{n_S,n_P,q,m}|v_{n_S,n_P,q,s,m}|^2$. The projector has reference probability
\[
 R_s=\frac{1}{2N_s^2}\sum_{q,m}
       \left|v_{0,0,q,s,m}-i(-1)^s v_{3,0,q,s,m}\right|^2.
\]
Exact evaluation gives $R_0>0.99945704$ and $R_1>0.99952632$. The normalized projection of the class reference has the pure motional state $\ket{\psi_s}_S\ket{0}_P$. The two normalized reference vectors have overlap $\sqrt{R_s}$, so the trace distance between their pure states is $\sqrt{1-R_s}$. 

We compute the reduced motional distance directly. For each preparation,
arrange the checkpoint amplitudes in a matrix $V$ whose columns are
indexed by source spin and memory. Write
$S=\operatorname{tr}(V^\dagger V)$, $G=V^\dagger V$ and $\tau=VV^\dagger/S$.
For $a=\sqrt{2}\ket{\psi_s}_S\ket{0}_P$ and $b=V^\dagger a$, the
Hermitian operator $aa^\dagger/2-\tau$ has trace zero and at most one
positive eigenvalue, since its quadratic form is nonpositive on
the orthogonal complement of $a$. The trace distance is the positive
eigenvalue when present and zero otherwise.

For a rational threshold $t>0$ set $B=tI+\tau$. By congruence with
$B^{-1/2}$, the condition $tI+\tau-aa^\dagger/2\ge0$ is equivalent to
$a^\dagger B^{-1}a/2\le1$. Multiplication verifies
$B[I-V(G+tSI)^{-1}V^\dagger]=tI$. The scalar test is therefore
\begin{equation}
 2-b^\dagger(G+tSI)^{-1}b\le2t .
 \label{sup:eq:reduced-motional-distance}
\end{equation}
We start with the bracket $[0,1]$ and test only its strictly positive
bisection midpoints. The calculation uses exact rational arithmetic on
the binary coefficients of the \path{state} array in the archived
pre-exchange checkpoint \path{data/objects/dual_future_18_8__e3c61615a10381a4.npz} in \path{ESM_2.zip} on Zenodo version~1 (\href{https://doi.org/10.5281/zenodo.24727225}{\nolinkurl{10.5281/zenodo.24727225}}). The verification script is in \path{Trace_Distance_Check.zip} on Zenodo version~2 (\href{https://doi.org/10.5281/zenodo.24883930}{\nolinkurl{10.5281/zenodo.24883930}}). It reads the checkpoint directly from the data archive and verifies its checksum. The resulting reduced reference
distance intervals are $[0.016952709389,0.016952709390]$ and
$[0.013255087486,0.013255087487]$ for preparations 0 and 1.
Partial trace contracts the pre-exchange model-to-reference distances,
so adding the respective radii gives model-to-target bounds of
$0.04421$ and $0.04295$ for the two reduced motional states.

All distances here refer to the same instant as $\epsilon_s^{\rm pre}$, after the post-restoration waits and downward ramp. The probability of any projector changes by at most the trace distance, hence $\Tr(\Pi_s^{\rm mot}\rho_s^{\rm pre})\ge R_s-\epsilon_s^{\rm pre}$. Rounding downward gives joint probabilities of at least $0.97220$ and $0.96983$ for the two model preparations. We evaluate this observable on the pre-exchange state. The protocol continues coherently to the final measurement, whose error bounds apply to the complete joint laws of $(M,Y)$.
Applying Lemma~\ref{sup:sp:score-transport} with
Eq.~\eqref{sup:sp:unequal-radii} gives
\begin{equation}
 G(P_{\rm model};q)\ge0.02516358,
 \qquad \Delta_{\rm model}\ge0.28176120.
\end{equation}

The total for each preparation adds the radiative jump contribution, each optical endpoint connection, and each RF error at its physical time. We use the full-precision component bounds and exact decoder endpoint coefficients. Section~\ref{sup:sp:static} gives the information assumptions for the classical comparison. Section~\ref{sup:sp:additional-noise} quantifies the remaining allowance for apparatus errors.

\section{Reference statistics and error bounds}
\label{sup:sec:provenance}

\subsection{The numerical endpoint as an exact reference}

The final decoder reference is a complex amplitude vector. For each
input state, the full endpoint column is normalized jointly over both
memory sectors and the retained source internal columns. Ideal joint-label readout of this normalized endpoint defines the reference distribution. The readout error budget bounds its total variation distance from the joint fluorescence distribution of the physical model.

The final decoder reference contains 1,152 amplitudes for each preparation, indexed by the probe and source motional levels, the probe label, and the source spin and memory. The oscillator dimensions are 18 and 8, respectively; the three internal labels each have two possible values.
The index $s$ labels independently prepared inputs. The probability
of $(m,y)$ for input state
$s$ is the sum of the
squared amplitudes over $n_P,n_S,\mathsf Q_S$, divided by the whole preparation
norm. Real and imaginary components are converted to exact rationals
before squaring and summing. This produces the entries in
Table~\ref{sup:tab:exactjoint}, whose printed decimals are illustrative.
The exact rational probabilities and the corresponding outward
intervals are supplied in \path{results/EXACT_PREDICTION_SUMMARY.json}.

\begin{table}[ht]
\centering
\caption{Source-conditional reference probabilities. The ordered pair lists memory first, probe second. The statistical
calculations use the exact rational values; displayed decimals are rounded.}
\label{sup:tab:exactjoint}
\begin{tabular}{crr}
\toprule
$(M,Y)$ & $P^{\rm ref}_0(M,Y)$ & $P^{\rm ref}_1(M,Y)$\\
\midrule
$(0,0)$ & 0.510239 & $6.00885\times10^{-5}$\\
$(0,1)$ & 0.489686 & $4.16596\times10^{-5}$\\
$(1,0)$ & $5.62913\times10^{-5}$ & 0.863140\\
$(1,1)$ & $1.89731\times10^{-5}$ & 0.136759\\
\bottomrule
\end{tabular}
\end{table}

The prediction rule uses the stored approximations to $5/16\pm\sqrt2/8$, displayed as $q_0\simeq0.489277$ and $q_1\simeq0.135723$. The exact coefficients, joint probabilities, contrast, gain and robustness coefficient are supplied in the Zenodo archive. The gain bound uses the exact stored coefficients and rigorous error enclosures.

\subsection{Final error and prediction bounds}

\begin{table}[ht]
\centering\small
\caption{Trace-distance, total-variation and prediction bounds for the fixed protocol. Each value is rounded toward its conservative limit.}
\label{sup:tab:finaltotals}
\begin{tabular}{lrr}
\toprule
Quantity & Input state 0 & Input state 1\\
\midrule
Pre-exchange trace-distance bound & 0.0272483 & 0.0296894\\
Final distribution error upper bound & 0.0344018 & 0.0367419\\
\midrule
\mbox{Record-based Brier gain lower bound} & \multicolumn{2}{c}{0.0251635}\\
\mbox{Probe bright-probability contrast lower bound} & \multicolumn{2}{c}{0.281761}\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{sup:tab:finaltotals} collects the final values.
The component enclosures combine into bounds for both preparations
and the full measurement sequence. The RF and counting certificates
come from their respective generators, and the optical comparison
comes from the full-generator residual. Section~\ref{sup:sp:additional-noise}
quantifies the remaining allowance for additional model errors.

\subsection{Comparing two estimates of the encoding and restoration boundaries}

The boundary comparison in the main text changes only the estimates
used in the encoding and restoration stages. The direct switch estimates, including their spectral endpoint connections, are below $0.0392986$ and $0.0422800$. Both routes add the same connection between $F_c$ and $F$, bounded by $1.31236\times10^{-6}$. The resulting direct bounds are 0.03930 and 0.04229, respectively (main-text Table~4).
The alternative route uses the short-window bounds in Sec.~\ref{sup:sp:boundary}.
All $\mathsf{D}$ boundaries, including its driven windows and final dark
window, retain exactly the same treatment in both routes.

For each input state, the readout-error total is formed anew as the sum of
the encoding and restoration boundary bound, the full decoding boundary bound, the common
continuous full Lindblad density residual, the $\mathsf{E}$-to-$\mathsf{A}$ connection,
the RF record-copy bound, the $\mathsf{A}$ transport plus subsequent motion,
and the final fluorescence measurement bound. Adding the nonnegative bounds as exact rationals gives readout-error bounds below $0.0675277$, $0.0698703$ for the
direct route and $0.0344018$, $0.0367419$ for the window route.
Their respective full-precision average radii inserted into the same score inequality
give lower bounds on the Brier gain of $-0.0139535$ and $+0.0251635$.

These are two certified estimates of the same physical evolution.
The script \path{scripts/derive_boundary_comparison.py} composes the
bounds and supplies the exact numerical results in
\path{results/boundary_comparison.json}.

\subsection{Conditional allowance for additional apparatus errors}
\label{sup:sp:additional-noise}

Suppose an enlarged apparatus model has additional trace
distances $\delta_s^{\rm pre}$ and final distribution error distances
$\delta_s^{\rm term}$ relative to the benchmark model. The triangle
inequality adds these quantities to the existing input-state radii.
For the illustrative 3\% pre-exchange and 4\% readout error levels, uniform sufficient allowances are, respectively,
\begin{equation}
 \delta_s^{\rm pre}\le0.00031064,
 \qquad \delta_s^{\rm term}\le0.00325816
 \quad (s=0,1),
 \label{sup:eq:si-checkpoint-noise-allowance}
\end{equation}
where the displayed allowances are rounded downward. For score
positivity, put
$\bar\epsilon_0\simeq0.0355718$ (using its exact value in the calculation) and
$\bar\delta=(\delta_0^{\rm term}+\delta_1^{\rm term})/2$.
The same record-based comparison gives
\begin{equation}
 G(P';q)\ge G_{\rm ref}
      -C_{\rm ref}(\bar\epsilon_0+\bar\delta)
      -2(\bar\epsilon_0+\bar\delta)^2 .
 \label{sup:eq:si-additional-score-allowance}
\end{equation}
Its right-hand side remains positive for
$\bar\delta<0.02172985$, a sufficient positivity allowance for this
comparison bound.

A rate becomes such an allowance only after specifying its generator
and controlling its action on the same evolution. If the additional
generator is $\Delta\mathcal L_t$, both evolutions are trace preserving
and completely positive, and their initial states agree, Duhamel
comparison and trace-norm contraction give the following bound. For
unbounded noise operators this requires a common domain, or a justified
convergent cutoff limit, as well as finiteness of the displayed integral:
\begin{equation}
 \Dtr(\rho_{\rm new}(T),\rho_0(T))
 \le\frac12\int_0^T
       \|\Delta\mathcal L_t[\rho_0(t)]\|_1\,dt.
 \label{sup:eq:si-additional-generator-comparison}
\end{equation}
Here $\rho_0$ is the state of the full benchmark model. For example, with
$\mathcal D[L]\rho=L\rho L^\dagger-\{L^\dagger L,\rho\}/2$,
independent symmetric heating
$\Delta\mathcal L=\sum_j\gamma_{{\rm h},j}(\mathcal D[a_j]+
\mathcal D[a_j^\dagger])$ has the sufficient bound
\begin{equation}
 \delta_{\rm heat}\le\sum_j\gamma_{{\rm h},j}\int_0^T
      \left(2\sqrt{\operatorname{tr}(\rho_0 N_j^2)}+1\right)dt,
 \qquad N_j=a_j^\dagger a_j,
 \label{sup:eq:si-heating-comparison}
\end{equation}
provided these moments are finite. For the static-frequency intervals
below, including noise directly in the nonoptical comparison yields
rate bounds from reference-state moments.

\subsubsection{Static-frequency intervals after restoration}

Consider the three intervals following source restoration in which
both trap frequencies are constant: the post-restoration wait
($20.1515\,\mu$s), the resonant exchange ($337.460\,\mu$s), and the
probe phase wait ($0.040179\,\mu$s). The optical, RF and ramp generators
are unchanged. Add independent heating and number dephasing during
the three indicated intervals,
\begin{equation}
 \Delta\mathcal L=\sum_{j=S,P}\bigl[
 \gamma_{\rm h}(\mathcal D[a_j]+\mathcal D[a_j^\dagger])+
 \kappa\mathcal D[N_j]\bigr].
 \label{sup:eq:si-static-noise}
\end{equation}
The rates are defined in the oscillator bases of the constant-frequency
intervals; both modes have the same nonnegative rates. For a density
operator $\sigma$ with finite moments,
\begin{equation}
 \frac12\|\mathcal D[N]\sigma\|_1
 \le\frac12\left(\Tr(\sigma N^2)+\sqrt{\Tr(\sigma N^4)}\right).
 \label{sup:eq:si-number-dephasing}
\end{equation}
Indeed, the positive jump term has trace $\Tr(\sigma N^2)$, and
$\|N^2\sigma\|_1\le\|N^2\sigma^{1/2}\|_2\|\sigma^{1/2}\|_2$.
Equation~\eqref{sup:eq:si-heating-comparison} follows by the analogous
trace-norm estimate for the sum of the two heating terms. In an
isolated mode with this heating generator,
$d\langle N\rangle/dt=\gamma_{\rm h}$; pure number dephasing gives
$\sigma_{nm}(t)=e^{-\kappa(n-m)^2t/2}\sigma_{nm}(0)$.

Reference-state moments suffice for the following interval estimate. For an unnormalized spectral reference vector $v_s$ on a constant-Hamiltonian
interval, use the normalized path
$\sigma_s=\ket{v_s}\bra{v_s}/\|v_s\|^2$.
Its half-trace-norm residual for the nominal Hamiltonian is bounded by
$\|\dot v_s+iH v_s/\hbar\|/\|v_s\|$, by removing the component parallel
to $v_s$ (the normalization derivative and scalar phase). The additional
generator acts on this same normalized reference path. Duhamel
comparison with the noisy physical CPTP propagator therefore adds
its integrated action to the nominal residual. This argument applies
on the finite-support spectral curves with the full-output residual
bound, under the assumption that the generators admit this
comparison on the reference curves.

For the normalization, the smallest certified norm of the spectral
reference endpoint after $\mathsf{A}$ is above $0.999999075$, and the sum of the
nonoptical bounds on the unnormalized vectors through the entrance to $\mathsf{D}$ is at most
$0.000595218570$. Unitary norm preservation and the triangle inequality
show that the endpoint vectors and the unnormalized spectral paths have norm at
least $m_*=0.999$ for either class. This includes the partial residual
integral within each static interval, and the explicit reference
truncation error when the probe becomes the active oscillator. Use this same
normalization lower bound for each nonoptical stage, whether noisy
or unchanged. The sum of the unnormalized errors divided by $m_*$ replaces the
single-normalization bound used for the nominal sequence. The optical comparison, restoration
endpoint connection, and the RF and counting contributions enter as before. The resulting uniform nominal pre-exchange and readout bounds are
$0.0296895$ and $0.0367425$, respectively; the mean nominal
readout bound is $0.0355724$. This slightly more conservative
normalization is used only in the additional-noise comparison.

Let $d_i$ denote the dimensionless duration of static interval
$i$, $T_i$ its physical duration, and $I_{ij,p}$ the upper bound on
$\sum_s\int_0^{d_i}\|N_j^{p/2}v_s(u)\|^2du$ for $p=2,4$.
The dimensionless spectral time $u$ is rescaled to the exact physical
time; the unnormalized vector error includes the residual due to rounding the time. With $k=1$ for a bound for either class, and $k=2$ for the
mean of the two classes, Cauchy--Schwarz in time and Jensen's inequality
for the square root give coefficients (in seconds)
\begin{align}
 c_{{\rm heat},ij}^{(k)}&=T_i\left(1+\frac{2}{m_*}
                 \sqrt{\frac{I_{ij,2}}{k d_i}}\right),\\
 c_{{\rm deph},ij}^{(k)}&=\frac{T_i}{2}\left(\frac{I_{ij,2}}{k d_i m_*^2}
               +\frac{1}{m_*}\sqrt{\frac{I_{ij,4}}{k d_i}}\right).
 \label{sup:eq:si-moment-coeffs}
\end{align}
The bound for the additional error on the interval is the sum over
modes of $\gamma_{\rm h} c_{{\rm heat},ij}^{(k)}+\kappa c_{{\rm deph},ij}^{(k)}$.
For a mean bound, the constant one in the heating estimate is
averaged, while the root of the mean second or fourth moment upper
bounds the mean of the roots. The nominal comparison and all
subsequent channels preserve the added trace-distance bound.

The dimensionless moment inputs are listed in Table~\ref{sup:tab:si-noise-moments}.
The last interval has the active probe first in the reference tensor.
The wait after restoration and the downward ramp contribute to the pre-exchange bound. The resonant exchange, upward ramp, numerical truncation and final wait complete the comparison up to $\mathsf{D}$.
The moment calculation concerns the three indicated static-frequency
intervals. Independent spectral propagation from the exchange input reproduced its moment integrals and unnormalized vector error bound. The other two intervals use their tabulated moment bounds.

\begin{table}[htbp]
\centering\small
\caption{Upper bounds on the dimensionless moment integrals,
summed over the two input states. Values in this table are rounded
upward. Calculations use the underlying full-precision bounds.}
\label{sup:tab:si-noise-moments}
\begin{tabular}{lrrrrr}
\toprule
Interval & $d_i$ (approx.) & $I_{S,2}$ & $I_{S,4}$ & $I_{P,2}$ & $I_{P,4}$\\
\midrule
Restoration wait &139.2773&1257.070&11365.84&0.011393&0.011399\\
Exchange &2332.3549&15464.45&125156.21&2073.651&8626.401\\
Probe phase wait &0.277696&0.831669&4.576051&0.839043&4.637448\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering\small
\caption{Sufficient additional rate allowances for the three static-frequency
intervals. The heating coefficient $c_{\rm heat}$ and number-dephasing coefficient
$c_{\rm deph}$ are rounded upward, and the margin $b_{\rm allow}$ is rounded downward.
The condition is $c_{\rm heat}\gamma_{\rm h}+c_{\rm deph}\kappa\le b_{\rm allow}$. The separate rate columns
set the other rate to zero and round conservatively.}
\label{sup:tab:si-rate-budgets}
\begin{tabular}{lrrrrr}
\toprule
Target & $c_{\rm heat}$ (s) & $c_{\rm deph}$ (s) & $b_{\rm allow}$ & $\gamma_{\rm h}$ (s$^{-1}$) & $\kappa$ (s$^{-1}$)\\
\midrule
Pre-exchange 3\% & $1.61871\times10^{-4}$ & $1.82326\times10^{-4}$ &0.00031054&1.91&1.70\\
Readout 4\% & $3.21381\times10^{-3}$ & $3.01599\times10^{-3}$ &0.00325756&1.01&1.08\\
Positive gain & $2.48202\times10^{-3}$ & $1.85044\times10^{-3}$ &0.02172925&8.75&11.74\\
\bottomrule
\end{tabular}
\end{table}

Summing the heating and dephasing coefficients above yields the sufficient
conditions in Table~\ref{sup:tab:si-rate-budgets}. Only the first wait
precedes the start of resonant exchange. The first two rows use $k=1$; the
last uses $k=2$ and the positive-gain inequality
Eq.~\eqref{sup:eq:si-additional-score-allowance} with the slightly enlarged
nominal mean radius. The last row certifies score positivity; the
first two rows impose the respective illustrative error budgets.
For example, $\gamma_{\rm h}=1,\kappa=0$ in inverse seconds gives a maximum
pre-exchange bound below $0.029852$, readout bound below $0.039957$, and gain
at least $0.02238$. At $\gamma_{\rm h}=2.5,\kappa=0$ the gain remains at least
$0.01816$. For $\gamma_{\rm h}=1$ and $T_{2,03}=100$ ms of isolated-mode pure
number dephasing (so $\kappa=20/9\,\mathrm{s}^{-1}$), the gain is at
least $0.01772$ under the same interval restriction. These examples
allocate the whole indicated additional allowance to this noise model.

\subsubsection{Full-duration requirements and final counting}

On a frequency ramp, define the added noise in the invariant-based
oscillator frame of Sec.~S1.2. Let $U_{\rm r}(t)$ map that frame to
the physical frame, and let $a_{j,{\rm r}}$ be the ladder operator
associated with $N_j$ in the scaled harmonic generator. The physical-frame
heating jumps are $a_j(t)=U_{\rm r}(t)a_{j,{\rm r}}U_{\rm r}(t)^\dagger$
and $a_j(t)^\dagger$. The number-dephasing jump is
$N_j(t)=a_j(t)^\dagger a_j(t)$. On the constant-frequency intervals
these operators are those of the corresponding oscillator bases.
The rates and the moment conditions below refer to these same operators.

To include symmetric heating throughout the pre-count sequence, one
can instead use Eq.~\eqref{sup:eq:si-heating-comparison} on the full model
state. If each mode and preparation obeys the time-RMS occupation condition
$T^{-1}\int_0^T\Tr(\rho_0 N_j(t)^2)dt\le\bar n_{\mathrm{rms}}^{\,2}$ over the interval of interest,
then equal rates give $\delta_{\rm heat}\le2\gamma_{\rm h} T(2\bar n_{\mathrm{rms}}+1)$.
For $\bar n_{\mathrm{rms}}=3$ this gives sufficient heating-only rates of
$0.108$, $0.369$ and $2.462\,\mathrm{s}^{-1}$ per mode for the 3\% pre-exchange,
4\% readout and positive-gain targets, respectively. These use the
original allowances and the nominal durations $205.151515\,\mu$s and
$630.378788\,\mu$s. Applying this illustrative requirement entails
verifying $\bar n_{\mathrm{rms}}\le3$ for the model trajectory. In the
same way, if the time-averaged fourth moment also satisfies
$T^{-1}\int_0^T\Tr(\rho_0 N_j(t)^4)dt\le 3^4$ for each mode and
preparation, Eq.~\eqref{sup:eq:si-number-dephasing} gives $\delta_\phi\le18\kappa T$.
For $\gamma_{\rm h}=0$, the sufficient $T_{2,03}$ values are above
$2.65$ s, $0.775$ s, and $0.117$ s for those same three targets.
For the separate counting stage,
motion-only trace-preserving noise leaves
$X\otimes I_{\rm mot}$ invariant in the adjoint noise generator,
including every threshold-count branch of the separable instrument
in Sec.~\ref{sup:sec:si-terminal-recoil}, under its motion-independent
rate and internal-control assumptions.

The calculation files \path{scripts/derive_motional_noise_allowances.py}
and \path{results/motional_noise_allowances.json} provide
the input identities, scalar calculations and an optional exchange-stage
recalculation. The full apparatus comparison combines these bounds with
those for optical and ramp-stage noise, radial motion, and diagonal
compensation errors.

\subsubsection{Diagonal compensation sensitivity}
\label{sup:sec:si-compensation-allowance}

Let $D_c(t)$ be a bounded self-adjoint mismatch in the optical
Hamiltonian in hertz, with the original jumps unchanged. Applying
Eq.~\eqref{sup:eq:si-additional-generator-comparison} to the commutator
$-2\pi i[D_c,\rho_0]$ gives
\begin{equation}
 \delta_c\le \pi\int (\lambda_{\max}(D_c)-\lambda_{\min}(D_c))\,dt.
 \label{sup:eq:si-comp-width}
\end{equation}
Indeed subtracting the scalar midpoint of its spectrum leaves the
commutator unchanged and bounds its norm by twice the remaining
operator norm. This holds for arbitrary normalized states and a
bounded internal-state operator tensored with the motional identity.

For the narrower model in which the logical and excited entries are
unchanged, let $\Pi_U$ project onto the other ground states, so
$D_c=\Pi_U D_c\Pi_U$, and define $p_U(t)=\Tr(\Pi_U\rho_0(t))$.
A purification of $\rho_0$ and contractivity under partial trace give
$\|[D_c,\rho_0]\|_1/2\le\sqrt{\langle D_c^2\rangle-
\langle D_c\rangle^2}\le a(t)\sqrt{p_U(t)}$, with
$a(t)=\|D_c(t)\|$. The rank-two commutator of a pure state has
half trace norm equal to the standard deviation of the Hamiltonian.
Thus, setting $B_c=2\pi\int a(t)dt$ and
$\overline p_U=\int a(t)p_U(t)dt/\int a(t)dt$, Cauchy--Schwarz yields
\begin{equation}
 \delta_c\le 2\pi\int a(t)\sqrt{p_U(t)}dt
 \le B_c\sqrt{\overline p_U}.
 \label{sup:eq:si-comp-leak}
\end{equation}
The same estimate holds with a nonnegative upper envelope for $a$,
provided the average uses that envelope. The populations refer to the
full model, including its optical excitation and decay.

We consider two alternative diagonal mismatch models for each pulse
segment, leaving every other term fixed. First, omit all compensation
on the other ground states. Second, retain the exact logical shifts
and use a common ground shift equal to the midpoint of the smallest
and largest nominal compensation entries on the remaining ground
states. The latter minimizes their maximum absolute diagonal mismatch
within this restricted scalar choice. The fourth-order compensation vanishes on those
remaining states in this model. We recompute the carrier and red-sideband matrices for all three optical stages and verify that their entries equal the fixed $C_2,C_4$ coefficients. Interval arithmetic on
all 121 durations and amplitudes gives the following bounds (actions
rounded upward; allowable populations and widths downward).

\begin{table}[htbp]
\centering\small
\caption{Additional diagonal compensation mismatch requirements. Each row
allocates the entire corresponding additional allowance to this error
alone. The populations are sufficient upper targets for each
preparation, averaged with the indicated norm envelope.}
\label{sup:tab:si-compensation}
\begin{tabular}{lrrr}
\toprule
Target & Width (Hz) & Omission $\overline p_U$ & Common shift $\overline p_U$\\
\midrule
Pre-exchange 3\% &0.566&$1.46\times10^{-11}$&$3.37\times10^{-6}$\\
Readout 4\% &3.96&$1.17\times10^{-9}$&$2.72\times10^{-4}$\\
Positive gain &26.4&$5.24\times10^{-8}$&$0.0121$\\
\bottomrule
\end{tabular}
\end{table}
The integrated mismatch bounds before exchange are at most
81.30 for omission and 0.16918 for the common shift. The corresponding readout bounds are at most 94.89 and 0.19748,
respectively. Table~\ref{sup:tab:si-compensation} uses the unrounded
interval results and Eq.~\eqref{sup:eq:si-comp-leak}. The table specifies
sufficient calibration and leakage targets for the two alternatives.
The remaining allowance can be shared among phase errors and dissipative effects of a compensation-field design. The script
\path{scripts/derive_compensation_allowance.py} and its JSON output in
\path{results/compensation_allowance.json} reproduce these
requirements from the supplied data.

\subsection{Certificate for the midpoint-compensated model}
\label{sup:sec:si-midpoint-certificate}
The full-trajectory condition in Eq.~\eqref{sup:eq:si-comp-leak} is sufficient but is not needed for a direct residual comparison to the same piecewise dressed reference. Define the alternative generator by retaining all terms of the original model except that on the nonlogical ground levels, in each optical segment, the compensation entries are set to their midpoint. The resulting difference is $\Delta\mathcal L_t=-2\pi i[D_c(t),\cdot]$, with $D_c=\Pi_U D_c\Pi_U$. The norm $a_j$ in segment $j$ is bounded by the half spread of its nonlogical $C_2$ entries multiplied by the certified amplitude scale; the $C_4$ entries vanish there.

Let $c_{js}$ bound the correction $\|(\mathsf G-J_{\rm log})\chi\|$ for preparation $s$ throughout segment $j$, and let $n_{js}>0$ bound $\|\psi\|$ from below. The internal rotating frame preserves the logical subspace, so the nonlogical ground projection of the reference satisfies
\begin{equation}
 \sqrt{\Tr(\Pi_U\rho_c(t))}
 =\frac{\|\Pi_U\psi(t)\|}{\|(\psi,F_c\psi)\|}
 \le c_{js}/n_{js}.
\end{equation}
The new continuous half-trace-norm residual is bounded by the old one plus $2\pi a_j c_{js}/n_{js}$. Integrating the added term over the exact segment duration $t_j$ gives $2\pi a_j t_j c_{js}/n_{js}$. This estimate acts on the reference and therefore needs no population bound on the unknown actual trajectory.

The junction accounting also changes. For the original real-dressed reference boundary difference $X_j$ that is propagated through the first $T=100\,\mathrm{ns}$ of the segment, let $b_{js}$ be the old direct (undamped) half-trace-norm bound on $X_j$. Denote the original and modified physical propagators by $\Phi$ and $\Phi'$. Their Duhamel difference, contraction on Hermitian trace-class operators, and $\|[D_c,X]\|_1\le 2a_j\|X\|_1$ imply
\begin{equation}
 \frac12\|(\Phi'_T-\Phi_T)X_j\|_1
 \le 4\pi a_j T b_{js}.
\end{equation}
The original short-window estimate and this additional term bound the modified propagation. The distances connecting the real and complex dressed references are unchanged, as are the direct junction comparisons and subsequent common-channel contraction. The endpoint and continuous-residual additions therefore sum over the relevant driven segments. This is a new comparison to the original numerical reference, rather than an assumption that the original physical trajectory is unchanged.

For each of the 121 segments and both preparations, we use the uniform-in-time correction and normalization bounds, the diagonal compensation coefficients and the direct switching-error bounds. Rigorous enclosures of the coefficients and $2\pi$ are used in the sum.

Table~\ref{sup:tab:si-midpoint} gives the resulting error bounds.
\begin{table}[htbp]
\centering\small
\caption{Additional half-trace-norm error and updated error bounds for the midpoint-compensation model.}
\label{sup:tab:si-midpoint}
\begin{tabular}{lrrr}
\toprule
Stage & Input & Additional error & Updated upper bound\\
\midrule
Pre-exchange & 0 & $6.535\times10^{-5}$ & 0.027314\\
Pre-exchange & 1 & $6.622\times10^{-5}$ & 0.029756\\
Readout & 0 & $7.001\times10^{-5}$ & 0.034472\\
Readout & 1 & $7.088\times10^{-5}$ & 0.036813\\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier
The corresponding reference-weighted nonlogical populations are bounded by $1.49\times10^{-7}$ before exchange and $1.30\times10^{-7}$ at the end of the optical sequence. Substituting the updated readout-error bounds into the gain inequality gives a gain lower bound of 0.02508 and a bright-probability contrast lower bound of 0.28162. The original overlap comparison gives joint source-restoration and probe-vacuum lower bounds of 0.97214 and 0.96977. The comparison holds all other axial-model terms fixed, including the pulse switches and common linewidth. The calculation and its full-precision results are supplied in the Zenodo archive.

\subsection{Reproducing the calculations}
\label{sup:sp:reproduction}

The Zenodo archive contains the fixed controls, atomic parameters, reference states and verification programs for main-text Theorem~1. Its \path{README.md} and \path{docs/REVIEWER_GUIDE.md} describe the commands below. Paths in this section refer to the extracted archive. The common launcher \path{reproduce.py} restores the exact calculation inputs in a separate working directory before each calculation. The original relative paths and file identities are recorded in \path{data/file_map.json}.

\paragraph{Optical and motional dynamics.}
Run \path{reproduce.py} with the \texttt{dynamics} task and a new external working directory, as described in the README. The driver \path{scripts/verify_primitive_chain.py} regenerates the spectra and model matrices, then checks the motional residuals, excited-state dressing, corrected finite reference, optical alignment, operator action, pulse boundaries and nonoptical transport. The eight groups of calculations and their dependencies are described in \path{docs/REPRODUCIBILITY_SCOPE.md}. The defining data include all control amplitudes and exact durations in \path{controls/}. The decoder target and decoding pulse selection are defined in \path{controls/optimize_split.py} and \path{controls/mixed_task.py}. The nonoptical endpoint bounds and their constituent data are identified in the file map and the complete model certificate.

\paragraph{RF transfer and photon counting.}
The \texttt{readout} task calls \path{scripts/verify_primitive_readout.py} to recalculate the RF and counting bounds. It evaluates the 32,768-step coherent-copy calculation, four 131,072-step readout RF comparisons, and the count-resolved uniformization using the regenerated RF bound. The supplied numerical output is \path{results/primitive_readout_replay.json}. The file map identifies the original rate and counting programs and their certificates.

\paragraph{Predictions and error budgets.}
The \texttt{quick} task calls \path{scripts/verify_published_results.py} to recalculate endpoint probabilities, Brier gain, component sums and the boundary comparison. The \texttt{restoration} task uses \path{scripts/verify_restoration.py} to evaluate the pre-exchange projection in Sec.~\ref{sup:sp:composition} from the supplied reference amplitudes. Exact fractions and rigorous intervals appear in \path{results/EXACT_PREDICTION_SUMMARY.json}. The total model error and component conditions are recorded in \path{results/TOTAL_DECLARED_MODEL_CERTIFICATE.json}. The \texttt{boundary}, \texttt{noise}, \texttt{compensation} and \texttt{midpoint} tasks provide the derived comparisons in \path{results/}. The main-text parameter table comes from \path{scripts/derive_physical_parameters.py}, executed with the \texttt{parameters} task. The README explains how to retain the reconstructed tree for further inspection.

\subsection{Arithmetic and verification scope}

The computations combine exact rational arithmetic on fixed coefficients, interval evaluation of elementary operations, and explicit bounds on floating-point rounding errors. The residual estimates include errors in forming the spectral transform and its departure from unitarity. Displacement and momentum estimates include output rows beyond the finite reference space and analytic bounds on the infinite tails. The Zenodo archive specifies the numerical libraries and exact coefficient conventions.

{\small
\setlength{\bibsep}{3pt plus 1pt minus 1pt}

}

\clearpage\endgroup

\end{document}